\pdftrailerid{}
\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}
\hypersetup{pdftitle={Noncommutative rank versus rank for matrix spaces of dimension s}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ncrk}{ncrk}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\fro}[1]{\|#1\|_F}
\newcommand{\nuc}[1]{\|#1\|_*}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\freefield}[1]{#1\langle\!(x_1,\dots,x_s)\!\rangle}

\begin{document}

\title[Noncommutative rank versus rank]{Noncommutative rank versus rank for matrix spaces of dimension $s$}
\author{Kunal Tyagi}

\begin{abstract}
Let $V$ be a nonzero space of matrices of dimension $s$ over a field of characteristic zero. Write $\rk(V)$ for the largest rank of an element of $V$ and $\ncrk(V)$ for its noncommutative rank. We prove $\ncrk(V)\le\frac{2s}{s+1}\rk(V)$. For odd $s$ equality holds for the exterior spaces used by Haagerup and Itoh and by Derksen and Makam. Hence the largest ratio $\ncrk/\rk$ over spaces of dimension at most $t$ equals $2-1/\lceil t/2\rceil$ for odd $t$, which answers, for odd $t$, a question of Tomar over these fields; for $t=4$ it lies in $[3/2,8/5]$. The proof combines operator scaling with a comparison of two fourth moments. It also gives two further bounds, both sharp for odd $s$. If $V\subseteq\C^{d\times d}$ contains $A_1,\dots,A_s$ with $\sum A_iA_i^*=\sum A_i^*A_i=I$, then some nonzero $X\in V$ has $\|X\|_*^2\ge\frac{s+1}{2s}\,d\,\|X\|_F^2$. If the semidefinite relaxation of the noncommutative Grothendieck problem is attained by lists of length $s$, its value is at most $\frac{2s}{s+1}$ times the optimum. For $p\ge q\ge2$, every space of real $p\times q$ matrices of codimension $h<q(1-1/p)$ is spanned by a family with scalar marginals; this threshold is sharp, and we determine the best eigenvalue ratio of such a family.
\end{abstract}


\maketitle

\section{Introduction}\label{sec:intro}

Let $\F$ be a field and $A_1,\dots,A_s\in\F^{m\times n}$. The linear matrix $A(x)=x_1A_1+\dots+x_sA_s$ has two ranks. Its \emph{commutative rank} is its rank over the field $\F(x_1,\dots,x_s)$ of rational functions. Its \emph{noncommutative rank} is its rank over the free skew field $\freefield{\F}$, in which the variables do not commute \cite{Coh95,FR04}. Both ranks depend only on the space $V=\spn\{A_1,\dots,A_s\}$. If $\F$ is infinite, the commutative rank equals
\[
 \rk(V)=\max\{\rank X:\ X\in V\}
\]
\cite[Section~3, Lemma~1]{FR04}. By a theorem of Fortin and Reutenauer \cite[Section~2, Theorem~1]{FR04} the noncommutative rank equals
\begin{equation}\label{eq:ncrk}
 \ncrk(V)=\min\bigl\{\,n-\dim W+\dim V(W)\ :\ W\subseteq\F^n\text{ a subspace}\,\bigr\},
\end{equation}
where $V(W)=\spn\{Aw:\ A\in V,\ w\in W\}$; see \cref{thm:FR} below. If $\F$ is infinite, then
\[
 \rk(V)\le\ncrk(V)\le2\rk(V)
\]
\cite[Corollary~2]{FR04}. The proof in \cite{FR04} uses a theorem of Flanders that needs a large field. Moshkovitz and Zhu point this out and prove that the noncommutative rank is at most twice the commutative rank over every field \cite[Section~1.1]{MZ26}. Computing $\rk(V)$ deterministically contains a case of polynomial identity testing; see \cite[Section~1.2]{GGOW20}. The noncommutative rank, in contrast, can be computed in deterministic polynomial time \cite{GGOW20,IQS18}. This gives a deterministic factor-$2$ approximation of the commutative rank, and Garg, Gurvits, Oliveira and Wigderson ask for a better ratio \cite[Section~1.3]{GGOW20}. Bl\"aser, Jindal and Pandey \cite{BJP18} answered this with a deterministic polynomial-time approximation scheme.

How large can $\ncrk(V)/\rk(V)$ be? Fortin and Reutenauer suggested that $3/2$ might be the answer \cite[Remark~1]{FR04}. Derksen and Makam showed that the ratio $(2p+1)/(p+1)$ is attained by the spaces $x\mapsto v\wedge x$ from $\Lambda^p\F^{2p+1}$ to $\Lambda^{p+1}\F^{2p+1}$, so that the factor $2$ is approached, and that the factor $2$ itself is never attained: $\ncrk(V)<2\rk(V)$ \cite[Proposition~1.11 and Theorem~1.15]{DM18}. The same exterior spaces appear earlier in the work of Haagerup and Itoh \cite[Theorem~1.1]{HI95}, where they show that the constant $2$ in Haagerup's noncommutative Grothendieck inequality \cite{Haa85} cannot be improved; see also Pisier's survey \cite[Lemma~11.2 and Theorem~11.3 in the numbering of arXiv:1101.4195v3]{Pis12}.

Tomar \cite{Tom26} studied how the ratio depends on the dimension of the space. For a field $\F$ and an integer $t\ge1$ he puts
\[
 \alpha_\F(t)=\sup\Bigl\{\frac{\ncrk(V)}{\operatorname{crk}(V)}\ :\ V\subseteq\F^{a\times b},\ \dim V\le t,\ \operatorname{crk}(V)>0\Bigr\},
\]
where $\operatorname{crk}$ is the commutative rank. Over every field he proves $\alpha_\F(1)=\alpha_\F(2)=1$, $\alpha_\F(3)=\frac32$, $\alpha_\F(4)\le\frac53$ and
\begin{equation}\label{eq:tomar}
 2-\frac1{\lceil t/2\rceil}\ \le\ \alpha_\F(t)\ \le\ 2-\frac1{3\cdot2^{t-4}}\qquad(t\ge4),
\end{equation}
and he asks whether the lower bound is the exact value for every $t$ \cite[Theorem~1.4 and Open question~(2)]{Tom26}. For $\F=\C$ the equality $\alpha_\F(2)=1$ also follows from Kronecker's canonical form of a matrix pencil \cite[Chapter~XII]{Gan59}.

\subsection{Main result}

\begin{theorem}\label{thm:main}
Let $\F\in\{\R,\C\}$, let $m,n\ge1$, and let $V\subseteq\F^{m\times n}$ be a nonzero subspace of dimension $s$. Then
\[
 \ncrk(V)\ \le\ \frac{2s}{s+1}\,\rk(V).
\]
For every odd $s\ge1$ there is a space $V$ of real square matrices of dimension $s$ with $\ncrk(V)=\frac{2s}{s+1}\rk(V)$, and its complex span has the same two ranks.
\end{theorem}

Since $2s/(s+1)$ increases with $s$, \cref{thm:main} gives the following values of Tomar's function over $\R$ and $\C$. Over these fields the commutative rank equals $\rk$.

\begin{corollary}\label{cor:alpha}
Let $\F\in\{\R,\C\}$. For every $t\ge1$,
\[
 \alpha_\F(t)\le2-\frac2{t+1}.
\]
If $t$ is odd, then $\alpha_\F(t)=2-\frac2{t+1}=2-\frac1{\lceil t/2\rceil}$. If $t$ is even, then $2-\frac2t\le\alpha_\F(t)\le2-\frac2{t+1}$; in particular $\frac32\le\alpha_\F(4)\le\frac85$.
\end{corollary}

By a reduction to $\C$, \cref{thm:main,cor:alpha} hold over every field of characteristic zero (\cref{cor:char0}).

\begin{table}[t]
\centering
\begin{tabular}{@{}lccccccc@{}}
\toprule
$t$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
lower bound $2-1/\lceil t/2\rceil$ & $1$ & $1$ & $3/2$ & $3/2$ & $5/3$ & $5/3$ & $7/4$\\
upper bound, \cref{cor:alpha} & $1$ & $4/3$ & $3/2$ & $8/5$ & $5/3$ & $12/7$ & $7/4$\\
upper bound, \cite{Tom26} & $1$ & $1$ & $3/2$ & $5/3$ & $11/6$ & $23/12$ & $47/24$\\
\bottomrule
\end{tabular}
\medskip
\caption{Bounds for $\alpha_\F(t)$ over a field $\F$ of characteristic zero (\cref{cor:alpha,cor:char0}). For $t\le2$ the exact value $1$ is due to \cite{Tom26}; over $\C$ it also follows from \cite{Gan59}. The bounds of \cite[Theorem~1.4]{Tom26} hold over every field.}
\label{tab:alpha}
\end{table}

\emph{Relation to earlier work.} For $t\le3$ the values in \cref{cor:alpha} were known, over every field, from \cite[Theorem~1.4]{Tom26}. The spaces that attain the bound for odd $s$ are the exterior spaces of \cite{HI95,DM18}. The new ingredient is the upper bound of \cref{thm:main}. It answers Tomar's question affirmatively for every odd $t$ over every field of characteristic zero, and for even $t\ge4$ it lowers the upper bound \eqref{eq:tomar}. Tomar's results hold over arbitrary fields and contain statements that do not follow from \cref{thm:main}, for instance that the bound $\lfloor 3r/2\rfloor$ is attained at every rank $r$ when $\dim V\le3$, and bounds in terms of the rank alone. Haagerup and Itoh \cite{HI95} and Pisier \cite[Section~11 of arXiv:1101.4195v3]{Pis12} use the exterior spaces as extremal examples for the noncommutative Grothendieck inequality. We did not find in these sources, or in \cite{FR04,DM18,GGOW20}, an upper bound on $\ncrk(V)/\rk(V)$ that depends on $\dim V$. We do not know the exact value of $\alpha_\F(t)$ for even $t\ge4$, nor whether \cref{thm:main} holds over fields of positive characteristic; see \cref{sec:open}.

\emph{Method.} The proof of \cref{thm:main} has three steps. First, the free skew field gives a square $k\times k$ compression of $V$, $k=\ncrk(V)$, whose coefficient matrices have no shrunk subspace. Second, operator scaling in the sense of Gurvits \cite{Gur04} (see also \cite{GGOW20}) changes bases on both sides so that the compressed matrices $B_1,\dots,B_s$ satisfy $\sum B_iB_i^*=I_k$ and $\sum B_i^*B_i\approx I_k$. Third, for a standard complex Gaussian vector $g$, the matrix $X=\sum g_iB_i$ has rank at most $\rk(V)$. The two moments $\E\|X\|_F^4\ge(1+\frac1s)k^2$ and $\E\tr(XX^*)^2\approx2k$ are related by $\|X\|_F^4\le\rk(V)\tr(XX^*)^2$, and this gives the bound. For the exterior spaces every inequality in this chain is an equality. We give complete proofs of the scaling steps.

\subsection{Further results}

The fourth-moment comparison also applies to a span that carries a doubly stochastic family. For $X\in\C^{d\times d}$ let $\|X\|_*$ be the nuclear norm (the sum of the singular values) and $\|X\|_F$ the Frobenius norm. Always $\|X\|_*^2\le d\|X\|_F^2$, and for $X\ne0$ equality holds if and only if $X$ is a multiple of a unitary matrix.

\begin{theorem}\label{thm:score}
Let $d\ge1$ and let $V\subseteq\C^{d\times d}$ be a subspace that contains matrices $A_1,\dots,A_s$ with
\[
 \sum_{i=1}^sA_iA_i^*=\sum_{i=1}^sA_i^*A_i=I_d .
\]
Let $K\in\C^{s\times s}$ be the Gram matrix $K_{ij}=\tr(A_i^*A_j)$. Then there is a nonzero $X\in V$ with
\[
 \|X\|_*^2\ \ge\ \frac{1+\tr(K^2)/d^2}{2}\,d\,\|X\|_F^2\ \ge\ \frac{s+1}{2s}\,d\,\|X\|_F^2 .
\]
For every odd $s$ there are $d$, $V$ and $A_1,\dots,A_s$ for which both inequalities are equalities for every nonzero $X\in V$.
\end{theorem}

The weaker statement with the factor $\frac12$ in place of $\frac{1+\tr(K^2)/d^2}{2}$ follows from Haagerup's noncommutative Grothendieck inequality, and the second inequality of \cref{thm:score} is also the case $\epsilon=0$ of \cref{prop:rounding} below (\cref{rem:haagerup}). The content of \cref{thm:score} is the improvement from $\frac12$ to $\frac{1+\tr(K^2)/d^2}{2}\ge\frac{s+1}{2s}$, together with its sharpness.

In quantum information terms (\cref{rem:quantum}), the hypothesis says that $V\subseteq\C^d\otimes\C^d$ supports a state of rank at most $s$ whose two marginals are maximally mixed, and the conclusion bounds from below the largest overlap of $V$ with a maximally entangled vector. One cannot ask for more than such a bound: for every $d\ge3$ there are spans that carry a doubly stochastic family but contain no invertible matrix at all (\cref{prop:skew}). For $d=3$ the span in \cref{prop:skew} is, up to a unitary change of basis, the span of the Kraus operators of a classical example, due to Landau and Streater \cite{LS93}, of a unital quantum channel that is not a convex combination of unitary conjugations; see also \cite{WH02,Gur02}. As a consequence of this example, the higher-dimensional analogue of \cite[Proposition~3.10(i)]{STT25} fails, which answers a question of Skalski, Todorov and Turowska \cite{STT25} in the negative. Part~(ii) of that proposition does not extend as stated either (\cref{rem:gamma}).

\Cref{sec:rounding} applies the same moments to the noncommutative Grothendieck problem, adapting the rounding argument of Naor, Regev and Vidick \cite{NRV14}: if the semidefinite relaxation is attained up to a factor $1-\epsilon$ by lists of length $s$, then the optimum over unitaries is at least $\frac{s+1}{2s}(1-\epsilon)^2$ times the relaxation, and this is sharp for $\epsilon=0$ and odd $s$ (\cref{prop:rounding}).

\Cref{sec:real} asks when a \emph{fixed} real span $V\subseteq\R^{p\times q}$ carries a frame, that is, a spanning family $X_1,\dots,X_N$ of $V$, with scalar marginals $\sum X_iX_i^\top\in\R I_p$ and $\sum X_i^\top X_i\in\R I_q$. Operator scaling does not answer this question, because it replaces $V$ by $PVQ$. For $p\ge q\ge2$ we show that every $V$ of codimension $h<q(1-1/p)$ carries such a frame, that this fails for some $V$ of each codimension $h\ge q(1-1/p)$, and that the best worst-case ratio of the extreme eigenvalues of the frame operator is $(p-1)q/((p-1)q-ph)$ (\cref{thm:threshold,thm:interval}).

\emph{Organization.} \Cref{sec:prelim} collects definitions and known facts, with proofs of the elementary ones. \Cref{sec:main} proves \cref{thm:main,cor:alpha} and extends them to fields of characteristic zero. \Cref{sec:score} proves \cref{thm:score} and discusses the skew example. \Cref{sec:rounding} contains the rounding bound and \cref{sec:real} the results on real spans. \Cref{sec:computations} describes computer checks of the finite identities and examples, exact except where stated; no proof depends on them. \Cref{sec:open} discusses scope and open problems.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}
For complex matrices of equal size, $\ip XY=\tr(X^*Y)$ and $\|X\|_F^2=\ip XX$. The singular values of $X$ are $\sigma_1(X)\ge\sigma_2(X)\ge\dots\ge0$, and $\|X\|_*=\sum_j\sigma_j(X)$. For real matrices $X^*=X^\top$. We write $M\succeq0$ ($M\succ0$) for a positive semidefinite (definite) Hermitian matrix. For a subspace $V\subseteq\F^{m\times n}$ and a subspace $W\subseteq\F^n$ we write $V(W)=\spn\{Aw:\ A\in V,\ w\in W\}$.

\subsection{The two ranks}

\begin{theorem}[Fortin and Reutenauer {\cite[Section~2, Theorem~1]{FR04}}]\label{thm:FR}
Let $\mathbb K$ be a commutative field, let $A_1,\dots,A_s\in\mathbb K^{m\times n}$ and $V=\spn\{A_i\}$. The rank of $A(x)=\sum_ix_iA_i$ over the free skew field $\freefield{\mathbb K}$ equals
\[
 \min\bigl\{\,n-\dim W+\dim V(W)\ :\ W\subseteq\mathbb K^n\text{ a subspace}\,\bigr\}.
\]
\end{theorem}

\Cref{thm:FR} is \cite[Section~2, Theorem~1]{FR04} rewritten. That theorem says: for $r<\min(m,n)$ the rank of $A(x)$ over the free skew field is at most $r$ if and only if, after changes of bases of $\mathbb K^m$ and $\mathbb K^n$, all $A_i$ have a common block of zeros of size $a\times b$ with $(m-a)+(n-b)=r$. A common $a\times b$ block of zeros is the same as a subspace $W$ of dimension $b$ with $\dim V(W)\le m-a$. The minimum in \cref{thm:FR} is at most $\min(m,n)$ (take $W=0$ or $W=\mathbb K^n$), and the two statements are equivalent. The same formula appears in \cite[Definition~2.1]{FSG23} together with other equivalent definitions. Over a skew field the rank of a matrix is the dimension of the right span of its columns, which equals the dimension of the left span of its rows \cite{Coh95}.

\begin{definition}\label{def:ranks}
For $\F\in\{\R,\C\}$ and a subspace $V\subseteq\F^{m\times n}$ put $\rk(V)=\max\{\rank X:\ X\in V\}$ and define $\ncrk(V)$ by \eqref{eq:ncrk}, with $W$ ranging over the $\F$-subspaces of $\F^n$. A tuple $C_1,\dots,C_s\in\F^{k\times k}$ has \emph{no shrunk subspace} if $\dim\sum_iC_iW\ge\dim W$ for every subspace $W\subseteq\F^k$, that is, if $\ncrk(\spn\{C_i\})=k$.
\end{definition}

\begin{lemma}\label{lem:basic}
For every subspace $V\subseteq\F^{m\times n}$, $\rk(V)\le\ncrk(V)\le\min(m,n)$.
\end{lemma}

\begin{proof}
For $A\in V$ and a subspace $W$, $\dim V(W)\ge\dim AW\ge\dim W-\dim\ker A$, so $n-\dim W+\dim V(W)\ge n-\dim\ker A=\rank A$. The upper bound follows from $W=0$ and $W=\F^n$.
\end{proof}

\begin{lemma}\label{lem:skewfield}
Let $D$ be a skew field and let $M\in D^{m\times n}$ have rank $k\ge1$. Then $M$ has an invertible $k\times k$ submatrix.
\end{lemma}

\begin{proof}
Choose $k$ columns of $M$ that form a basis of the right span of the columns. They form a matrix $N\in D^{m\times k}$ with $Nv=0\Rightarrow v=0$ for $v\in D^k$. We show by induction on $k$ that some $k$ rows of such an $N$ form an invertible matrix. If $k=1$, $N$ has a nonzero entry. Let $k>1$. The first column of $N$ is nonzero, since $Ne_1\ne0$. After permuting rows we may assume $N_{11}\ne0$. Let $E\in D^{m\times m}$ be the invertible matrix that subtracts $N_{i1}N_{11}^{-1}$ times row $1$ from row $i$ for every $i\ge2$. Then
\[
 EN=\begin{pmatrix}N_{11}&u\\0&N'\end{pmatrix},\qquad N'\in D^{(m-1)\times(k-1)} .
\]
If $N'v'=0$, then $v=(-N_{11}^{-1}uv',v')$ satisfies $ENv=0$, hence $v=0$ and $v'=0$. By induction some rows $S$ of $N'$ form an invertible $(k-1)\times(k-1)$ matrix. The rows $\{1\}\cup S$ of $EN$ form a block triangular matrix with invertible diagonal blocks, which is invertible. Since $E$ adds multiples of row $1$ to the other rows, these rows of $EN$ are obtained from the same rows of $N$ by an invertible (unipotent) row operation. So the rows $\{1\}\cup S$ of $N$ form an invertible matrix.
\end{proof}

\begin{lemma}\label{lem:realcomplex}
Let $V\subseteq\R^{m\times n}$ and let $V_\C=V+iV\subseteq\C^{m\times n}$ be its complex span. Then $\dim_\C V_\C=\dim_\R V$, $\rk(V_\C)=\rk(V)$ and $\ncrk(V_\C)=\ncrk(V)$.
\end{lemma}

\begin{proof}
A real basis $A_1,\dots,A_s$ of $V$ is linearly independent over $\C$: taking real and imaginary parts of $\sum(a_j+ib_j)A_j=0$ gives $a=b=0$.

\emph{Rank.} Clearly $\rk(V)\le\rk(V_\C)$. Let $t=\rk(V_\C)$. Some $t\times t$ minor of $\sum_ix_iA_i$ is a polynomial in $x$ with real coefficients that is nonzero at some point of $\C^s$. A nonzero real polynomial does not vanish on all of $\R^s$, so some real point gives a real matrix of rank at least $t$.

\emph{Noncommutative rank.} For a complex subspace $W\subseteq\C^n$ let $f(W)=\dim V_\C(W)-\dim W$. Since $V_\C(W_1+W_2)=V_\C(W_1)+V_\C(W_2)$ and $V_\C(W_1\cap W_2)\subseteq V_\C(W_1)\cap V_\C(W_2)$,
\[
 f(W_1+W_2)+f(W_1\cap W_2)\le f(W_1)+f(W_2).
\]
Let $f^*=\min f$. If $W_1,W_2$ are minimizers, then so are $W_1+W_2$ and $W_1\cap W_2$, because both values are at least $f^*$ and their sum is at most $2f^*$. Let $W^*$ be a minimizer of largest dimension. Then $W^*+W$ is a minimizer for every minimizer $W$, so $W\subseteq W^*$. Complex conjugation maps $V_\C$ onto itself, so $V_\C(\overline W)=\overline{V_\C(W)}$ and $f(\overline W)=f(W)$. Hence $\overline{W^*}$ is a minimizer of the same dimension, and $\overline{W^*}=W^*$. A conjugation-invariant subspace is spanned by its real points: with $U=W^*\cap\R^n$ we have $W^*=U+iU$ and $\dim_\R U=\dim_\C W^*$. Moreover $V_\C(U+iU)$ is the complex span of $V(U)$, so $\dim_\C V_\C(W^*)=\dim_\R V(U)$. Thus $n-\dim U+\dim V(U)=n+f^*=\ncrk(V_\C)$, which gives $\ncrk(V)\le\ncrk(V_\C)$. Conversely, for a real subspace $U$ the same identities give $f(U+iU)=\dim V(U)-\dim U$, so $\ncrk(V_\C)\le\ncrk(V)$.
\end{proof}

\subsection{Fourth moments}

\begin{lemma}\label{lem:moments}
Let $A_1,\dots,A_s\in\C^{m\times n}$ and put
\[
 L=\sum_iA_iA_i^*,\qquad R=\sum_iA_i^*A_i,\qquad K_{ij}=\tr(A_i^*A_j).
\]
Let $z$ be a random vector in $\C^s$ with finite fourth moments and, for some $\theta>0$,
\begin{equation}\label{eq:wick}
 \E\bigl[z_i\overline{z_j}z_k\overline{z_l}\bigr]=\theta\,(\delta_{ij}\delta_{kl}+\delta_{il}\delta_{jk})\qquad\text{for all }i,j,k,l .
\end{equation}
Let $X=\sum_iz_iA_i$. Then
\begin{align}
 \E\|X\|_F^4&=\theta\bigl((\tr K)^2+\tr K^2\bigr), \label{eq:m1}\\
 \E\,(XX^*)^2&=\theta\Bigl(L^2+\sum_iA_iRA_i^*\Bigr),\qquad
 \E\,(X^*X)^2=\theta\Bigl(R^2+\sum_iA_i^*LA_i\Bigr), \label{eq:m2}\\
 \E\tr(XX^*)^2&=\theta\,(\tr L^2+\tr R^2). \label{eq:m3}
\end{align}
\end{lemma}

\begin{proof}
We have $\|X\|_F^2=\sum_{i,j}\overline{z_i}z_jK_{ij}$, so $\|X\|_F^4=\sum\overline{z_i}z_j\overline{z_k}z_lK_{ij}K_{kl}$. By \eqref{eq:wick}, $\E[\overline{z_i}z_j\overline{z_k}z_l]=\theta(\delta_{ij}\delta_{kl}+\delta_{jk}\delta_{il})$, which gives $\theta(\sum K_{ii}K_{kk}+\sum K_{ij}K_{ji})$, that is \eqref{eq:m1}. Next,
\[
 (XX^*)^2=\sum_{i,j,k,l}z_i\overline{z_j}z_k\overline{z_l}\,A_iA_j^*A_kA_l^*,
\]
and \eqref{eq:wick} turns its expectation into
\[
 \theta\Bigl(\sum_{i,k}A_iA_i^*A_kA_k^*+\sum_{i,j}A_iA_j^*A_jA_i^*\Bigr),
\]
the first identity of \eqref{eq:m2}. The second is the same computation for $X^*X=\sum\overline{z_i}z_jA_i^*A_j$. Taking traces, $\tr\sum_iA_iRA_i^*=\tr(R\sum_iA_i^*A_i)=\tr R^2$, which gives \eqref{eq:m3}.
\end{proof}

\begin{lemma}\label{lem:vectors}
\begin{enumerate}
\item A standard complex Gaussian vector $g\in\C^s$ (independent coordinates $(\xi+i\eta)/\sqrt2$ with $\xi,\eta$ independent standard normal) satisfies $\E g_i\overline{g_j}=\delta_{ij}$ and \eqref{eq:wick} with $\theta=1$.
\item Let $z\in\C^s$ be random with the following law: with probability $\frac1{s+1}$, $z=\sqrt s\,e_j$ for a uniformly chosen $j\in\{1,\dots,s\}$; with probability $\frac s{s+1}$, the coordinates of $z$ are independent and uniform on $\{1,i,-1,-i\}$. Then $\E z_i\overline{z_j}=\delta_{ij}$ and $z$ satisfies \eqref{eq:wick} with $\theta=\frac s{s+1}$. This law is supported on at most $4^s+s$ points.
\item The statement of (2) remains true if the coordinates in the second case are independent and uniform on the cube roots of unity $\{1,e^{2\pi i/3},e^{-2\pi i/3}\}$. This law is supported on at most $3^s+s$ points.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The coordinates satisfy $\E g_i=\E g_i^2=0$ and $\E|g_i|^2=1$. By the Isserlis (Wick) formula for the jointly Gaussian real and imaginary parts, $\E[g_i\overline{g_j}g_k\overline{g_l}]=\E[g_i\overline{g_j}]\E[g_k\overline{g_l}]+\E[g_i\overline{g_l}]\E[g_k\overline{g_j}]+\E[g_ig_k]\E[\overline{g_j}\overline{g_l}]$, and the last term vanishes.

(2) For a uniform fourth root of unity $\omega$ one has $\E\omega=\E\omega^2=0$ and $|\omega|=1$. For the phase part, $\E z_i\overline{z_j}=\delta_{ij}$, and $\E[z_i\overline{z_j}z_k\overline{z_l}]$ equals $1$ if $\{i,k\}=\{j,l\}$ as multisets and $0$ otherwise. (If $i=k\ne j=l$ the value is $\E z_i^2\,\E\overline{z_j}^2=0$.) So it equals $\delta_{ij}\delta_{kl}+\delta_{il}\delta_{jk}-\delta_{ijkl}$, where $\delta_{ijkl}=1$ if $i=j=k=l$ and $0$ otherwise. For the basis part, $\E z_i\overline{z_j}=\delta_{ij}$ and $\E[z_i\overline{z_j}z_k\overline{z_l}]=s\,\delta_{ijkl}$. The mixture has second moments $\delta_{ij}$ and fourth moments
\[
 \frac s{s+1}\bigl(\delta_{ij}\delta_{kl}+\delta_{il}\delta_{jk}-\delta_{ijkl}\bigr)+\frac1{s+1}\,s\,\delta_{ijkl}=\frac s{s+1}\bigl(\delta_{ij}\delta_{kl}+\delta_{il}\delta_{jk}\bigr).
\]

(3) The proof of (2) used only $\E\omega=\E\omega^2=0$ and $|\omega|=1$. A uniform cube root of unity $\omega$ has these properties, since $1+e^{2\pi i/3}+e^{-2\pi i/3}=0$ and $\omega^2$ is again a uniform cube root of unity.
\end{proof}

\begin{lemma}\label{lem:sv}
Let $X$ be a complex matrix. If $\rank X\le r$, then $\|X\|_F^4\le r\tr(XX^*)^2$. In general
\[
 \|X\|_F^6\le\|X\|_*^2\tr(XX^*)^2\qquad\text{and}\qquad\|X\|_*^2\le\rank(X)\,\|X\|_F^2 .
\]
\end{lemma}

\begin{proof}
With $\sigma_j=\sigma_j(X)$ we have $\|X\|_F^2=\sum\sigma_j^2$, $\tr(XX^*)^2=\sum\sigma_j^4$ and $\|X\|_*=\sum\sigma_j$. The first and the last inequality are the Cauchy--Schwarz inequality over the at most $r$ (respectively $\rank X$) nonzero $\sigma_j$. The second is H\"older's inequality $\sum\sigma_j^{2/3}\sigma_j^{4/3}\le(\sum\sigma_j)^{2/3}(\sum\sigma_j^4)^{1/3}$, raised to the third power.
\end{proof}

\section{Proof of the main theorem}\label{sec:main}

Until \cref{sec:char0}, $V\subseteq\C^{m\times n}$ is a nonzero complex subspace with basis $A_1,\dots,A_s$, and $r=\rk(V)$, $k=\ncrk(V)$. By \cref{lem:basic}, $k\ge r\ge1$.

\begin{lemma}[A square compression]\label{lem:compress}
There are sets $\mathcal I\subseteq\{1,\dots,m\}$ and $\mathcal J\subseteq\{1,\dots,n\}$ with $|\mathcal I|=|\mathcal J|=k$ such that the submatrices $C_i=A_i[\mathcal I,\mathcal J]\in\C^{k\times k}$ have no shrunk subspace. Moreover $\rank\sum_iy_iC_i\le r$ for every $y\in\C^s$.
\end{lemma}

\begin{proof}
By \cref{thm:FR} the matrix $A(x)$ has rank $k$ over the free skew field $\freefield{\C}$. By \cref{lem:skewfield} it has an invertible $k\times k$ submatrix $A(x)[\mathcal I,\mathcal J]=\sum_ix_iC_i$. Its rank over the free skew field is $k$, so \cref{thm:FR}, applied to $C_1,\dots,C_s$, gives $\min_W(k-\dim W+\dim\sum_iC_iW)=k$. This is the absence of shrunk subspaces. The last claim holds because $\sum_iy_iC_i$ is a submatrix of $\sum_iy_iA_i\in V$.
\end{proof}

The next two lemmas are operator scaling. For $C_1,\dots,C_s\in\C^{k\times k}$ and $w\succ0$ put
\[
 T(w)=\sum_{i=1}^sC_iwC_i^* .
\]
Gurvits defined the capacity $\inf\{\det T(w)/\det w:\ w\succ0\}$ and proved that it is positive exactly when there is no shrunk subspace, and that alternating normalization then converges to a doubly stochastic tuple \cite{Gur04}; see \cite[Sections~2.1--2.2]{GGOW20} and \cite[Theorem~2.3]{FSG23}. We need one direction of each statement. We give self-contained proofs.

\begin{lemma}[Positive capacity]\label{lem:capacity}
If $C_1,\dots,C_s\in\C^{k\times k}$ have no shrunk subspace, there is $c>0$ with
\[
 \det T(w)\ \ge\ c\,\det w\qquad\text{for all }w\succ0 .
\]
\end{lemma}

\begin{proof}
Let $w=\sum_{j=1}^k\lambda_ju_ju_j^*$ with $\lambda_1\ge\dots\ge\lambda_k>0$ and $u_1,\dots,u_k$ orthonormal. Then
\[
 T(w)=\sum_{i=1}^s\sum_{h=1}^k\lambda_h\,(C_iu_h)(C_iu_h)^* = M\Lambda M^*,
\]
where $M$ is the $k\times sk$ matrix with columns $C_iu_h$, indexed by the pairs $(i,h)$, and $\Lambda$ is diagonal with entry $\lambda_h$ at $(i,h)$. By the Cauchy--Binet formula
\begin{equation}\label{eq:cb}
 \det T(w)=\sum_{S}|\det M_S|^2\prod_{(i,h)\in S}\lambda_h ,
\end{equation}
where $S$ runs over the $k$-element sets of pairs and $M_S$ is the $k\times k$ matrix of the corresponding columns. All terms are nonnegative.

Call a sequence of pairs $(i_1,h_1),\dots,(i_k,h_k)$ \emph{admissible} if $h_j\le j$ for every $j$. Such a sequence can be chosen with linearly independent columns $C_{i_j}u_{h_j}$. Indeed, choose them one at a time. At step $j$ the vectors $C_iu_h$ with $h\le j$ span $\sum_iC_i\spn\{u_1,\dots,u_j\}$, which has dimension at least $j$ because there is no shrunk subspace. So one of them lies outside the span of the $j-1$ vectors chosen before. For an admissible sequence with independent columns, the pairs are distinct and form a set $S$ in \eqref{eq:cb}, and $\prod_j\lambda_{h_j}\ge\prod_j\lambda_j=\det w$ because $h_j\le j$ and the $\lambda$ decrease. Hence
\[
 \det T(w)\ \ge\ D(u)^2\det w,\qquad D(u)=\max\bigl|\det[C_{i_1}u_{h_1},\dots,C_{i_k}u_{h_k}]\bigr| ,
\]
the maximum taken over all admissible sequences. By the argument above $D(u)>0$ for every orthonormal basis $u=(u_1,\dots,u_k)$. As a maximum of finitely many continuous functions, $D$ is continuous on the compact set of orthonormal bases (the unitary group). So $c=\min_uD(u)^2>0$, and $c$ does not depend on $w$.
\end{proof}

\begin{lemma}[Balancing]\label{lem:balance}
Let $C_1,\dots,C_s\in\C^{k\times k}$ have no shrunk subspace. For every $\eta>0$ there are invertible $P,Q\in\C^{k\times k}$ such that $B_i=PC_iQ$ satisfy
\[
 \sum_{i=1}^sB_iB_i^*=I_k,\qquad \tr\Bigl(\sum_{i=1}^sB_i^*B_i\Bigr)=k,\qquad \Bigl\|\sum_{i=1}^sB_i^*B_i-I_k\Bigr\|_F^2\le2k\eta .
\]
\end{lemma}

\begin{proof}
For $w\succ0$, $T(w)\succ0$ by \cref{lem:capacity}, and $\varphi(w)=\log\det T(w)-\log\det w$ is bounded below by $\log c$. Let $\varphi^*=\inf_{w\succ0}\varphi(w)$ and choose $w\succ0$ with $\varphi(w)\le\varphi^*+\eta$. Put
\[
 P=T(w)^{-1/2},\quad Q=w^{1/2},\quad B_i=PC_iQ,\quad R_B=\sum_iB_i^*B_i .
\]
Then $\sum_iB_iB_i^*=T(w)^{-1/2}T(w)T(w)^{-1/2}=I_k$, and $\tr R_B=\tr\sum_iB_iB_i^*=k$. The matrix $R_B$ is positive definite. Otherwise some $v\ne0$ has $B_iv=0$ for all $i$, so $C_i(Qv)=0$ for all $i$, and $W=\spn\{Qv\}$ would be a shrunk subspace.

Let $w'=w^{1/2}R_B^{-1}w^{1/2}\succ0$. Since $C_iw^{1/2}=T(w)^{1/2}B_i$,
\[
 T(w')=T(w)^{1/2}\Bigl(\sum_iB_iR_B^{-1}B_i^*\Bigr)T(w)^{1/2},\qquad \det w'=\frac{\det w}{\det R_B},
\]
and therefore
\[
 \varphi(w')-\varphi(w)=\log\det\Bigl(\sum_iB_iR_B^{-1}B_i^*\Bigr)+\log\det R_B .
\]
The matrix $\sum_iB_iR_B^{-1}B_i^*$ is positive definite (it is congruent to $T(w')$) and has trace $\tr(R_B^{-1}\sum_iB_i^*B_i)=k$. By the inequality of arithmetic and geometric means its determinant is at most $1$. Hence
\[
 \varphi^*\le\varphi(w')\le\varphi(w)+\log\det R_B\le\varphi^*+\eta+\log\det R_B,
\]
so $\log\det R_B\ge-\eta$. Let $\mu_1,\dots,\mu_k>0$ be the eigenvalues of $R_B$. They satisfy $\sum_j\mu_j=k$, so $0<\mu_j\le k$, and $\sum_j(\mu_j-1-\log\mu_j)=-\log\det R_B\le\eta$. For $0<x\le1$,
\[
 x-1-\log x=\int_x^1\frac{1-t}t\,dt\ge\int_x^1(1-t)\,dt=\frac{(1-x)^2}2,
\]
and for $1\le x\le k$,
\[
 x-1-\log x=\int_1^x\frac{t-1}t\,dt\ge\int_1^x\frac{t-1}k\,dt=\frac{(x-1)^2}{2k}.
\]
So $(\mu_j-1)^2\le2k(\mu_j-1-\log\mu_j)$ for every $j$, and $\|R_B-I_k\|_F^2=\sum_j(\mu_j-1)^2\le2k\eta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main} over $\C$]
Let $C_1,\dots,C_s$ be as in \cref{lem:compress}, let $\eta>0$, and let $B_i=PC_iQ$ be as in \cref{lem:balance}. For every $y\in\C^s$,
\[
 \rank\sum_iy_iB_i=\rank P\Bigl(\sum_iy_iC_i\Bigr)Q\le r .
\]
Let $g$ be a standard complex Gaussian vector in $\C^s$ and $X=\sum_ig_iB_i$. Apply \cref{lem:moments} with $\theta=1$ (\cref{lem:vectors}(1)) to the matrices $B_i$, for which $L=I_k$ and $R=R_B$. The Gram matrix $K$ is positive semidefinite of size $s$ with $\tr K=\sum_i\|B_i\|_F^2=\tr R_B=k$, so $\tr K^2\ge(\tr K)^2/s=k^2/s$. Also $\tr R_B^2=\|R_B-I_k\|_F^2+2\tr R_B-k\le k+2k\eta$. By \eqref{eq:m1}, \cref{lem:sv} and \eqref{eq:m3},
\begin{align*}
 \Bigl(1+\frac1s\Bigr)k^2\ &\le\ k^2+\tr K^2\ =\ \E\|X\|_F^4\ \le\ r\,\E\tr(XX^*)^2\\
 &=\ r\,(k+\tr R_B^2)\ \le\ 2rk(1+\eta).
\end{align*}
Dividing by $k$ and letting $\eta\to0$ gives $(1+\frac1s)k\le2r$, that is $k\le\frac{2s}{s+1}r$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main} over $\R$]
Let $V\subseteq\R^{m\times n}$ be nonzero of dimension $s$. By \cref{lem:realcomplex} the complex span $V_\C$ has dimension $s$, $\rk(V_\C)=\rk(V)$ and $\ncrk(V_\C)=\ncrk(V)$. Apply the complex case to $V_\C$.
\end{proof}

\begin{remark}\label{rem:fsg}
A second route avoids the free skew field. Franks, Soma and Goemans \cite[Theorem~3.9]{FSG23} prove that a rectangular tuple whose span has noncommutative rank at least $k$ admits, for every $\epsilon>0$, a scaling $B_i=PA_iQ$ with $\sum B_iB_i^*\preceq I$, $\sum B_i^*B_i\preceq I$ and $\tr\sum B_iB_i^*\ge k-\epsilon$. For such a tuple $\tr L^2\le\tr L$ and $\tr R^2\le\tr R$, and the moment comparison above gives $(1+\frac1s)t^2\le2rt$ for $t=\tr\sum B_iB_i^*$, hence again $k\le\frac{2s}{s+1}r$.
\end{remark}

\subsection{The exterior spaces}

Let $s=2a+1$ with $a\ge0$, and let $e_1,\dots,e_s$ be the standard basis of $\C^s$. The exterior powers $\Lambda^a\C^s$ and $\Lambda^{a+1}\C^s$ have the orthonormal bases $e_J=e_{j_1}\wedge\dots\wedge e_{j_a}$, $J=\{j_1<\dots<j_a\}$, and $e_{J'}$, $|J'|=a+1$. Both have dimension
\[
 d=\binom{s}{a}=\binom{s}{a+1}.
\]
Let $C_i\in\R^{d\times d}$ be the matrix of $x\mapsto e_i\wedge x$ from $\Lambda^a\C^s$ to $\Lambda^{a+1}\C^s$ in these bases. Thus $C_ie_J=0$ if $i\in J$, and $C_ie_J=\pm e_{J\cup\{i\}}$ if $i\notin J$, with sign $(-1)^{|\{j\in J:\ j<i\}|}$. Let $V_s=\spn\{C_1,\dots,C_s\}$. For $s=3$ this is, up to the identification $\Lambda^2\C^3\cong\C^3$, the space of $3\times3$ skew-symmetric matrices.

\begin{proposition}[Exterior spaces]\label{prop:exterior}
Let $s=2a+1$ and $d=\binom sa$. Then:
\begin{enumerate}
\item $\sum_iC_iC_i^*=\sum_iC_i^*C_i=(a+1)I_d$, and $\tr(C_i^*C_j)=\delta_{ij}\binom{s-1}{a}$.
\item For every nonzero $z\in\C^s$, the matrix $X_z=\sum_iz_iC_i$ has exactly $\binom{s-1}a=\frac{s+1}{2s}d$ nonzero singular values, all equal to $\|z\|$. In particular $\rk(V_s)=\frac{s+1}{2s}d$ and $\nuc X^2=\frac{s+1}{2s}\,d\,\fro X^2$ for every $X\in V_s$.
\item $\ncrk(V_s)=d$. Hence $\ncrk(V_s)=\frac{2s}{s+1}\rk(V_s)$ and $\dim V_s=s$.
\end{enumerate}
The same statements hold for the real span of $C_1,\dots,C_s$.
\end{proposition}

\begin{proof}
(1) $C_i^*C_i$ is the orthogonal projection onto $\spn\{e_J:\ i\notin J\}$, so $\sum_iC_i^*C_i$ multiplies $e_J$ by $s-a=a+1$. Similarly $C_iC_i^*$ is the projection onto $\spn\{e_{J'}:\ i\in J'\}$, and $\sum_iC_iC_i^*$ multiplies $e_{J'}$ by $|J'|=a+1$. For $i\ne j$ and every $J$, the vectors $C_ie_J$ and $C_je_J$ are zero or multiples of different basis vectors, so $\tr(C_i^*C_j)=\sum_J\ip{C_ie_J}{C_je_J}=0$. Finally $\|C_i\|_F^2=|\{J:\ i\notin J\}|=\binom{s-1}a$.

(2) The matrix $X_z$ represents $x\mapsto z\wedge x$ with $z=\sum_iz_ie_i$. Let $U$ be a unitary matrix on $\C^s$ with $Uz=\|z\|e_1$, and let $\Lambda^jU$ be the induced unitary operators on $\Lambda^j\C^s$. Since $(\Lambda^{a+1}U)(z\wedge x)=(Uz)\wedge(\Lambda^aU)x$,
\[
 X_z=\|z\|\,(\Lambda^{a+1}U)^*\,C_1\,(\Lambda^aU).
\]
The matrix $C_1$ maps the orthonormal vectors $e_J$, $1\notin J$, to orthonormal vectors and kills the others. So $C_1$ is a partial isometry of rank $\binom{s-1}a$. Now $\binom{s-1}a=\binom{2a}a$ and $d=\binom{2a+1}a=\frac{2a+1}{a+1}\binom{2a}a$, so $\binom{s-1}a=\frac{a+1}{2a+1}d=\frac{s+1}{2s}d$. If all nonzero singular values of $X$ equal $\sigma$ and there are $t$ of them, then $\nuc X^2=t^2\sigma^2=t\fro X^2$.

(3) Let $W\subseteq\C^d$ be a subspace with orthogonal projection $\Pi$, and put $N=\sum_iC_i\Pi C_i^*$. The range of $N$ is $\sum_i\operatorname{range}(C_i\Pi)=V_s(W)$. By (1), $N\preceq\sum_iC_iC_i^*=(a+1)I_d$ and $\tr N=\tr(\Pi\sum_iC_i^*C_i)=(a+1)\dim W$. A positive semidefinite matrix with eigenvalues at most $a+1$ and trace $(a+1)\dim W$ has rank at least $\dim W$. So $\dim V_s(W)\ge\dim W$ for every $W$, and $\ncrk(V_s)=d$ by \eqref{eq:ncrk} and \cref{lem:basic}. The $C_i$ are nonzero and pairwise orthogonal, so $\dim V_s=s$.

The matrices $C_i$ are real. By \cref{lem:realcomplex}, their real span has the same dimension, rank and noncommutative rank as $V_s$.
\end{proof}

\begin{proof}[Proof of the sharpness part of \cref{thm:main}]
For odd $s$ take the real span of the matrices $C_i$ of \cref{prop:exterior}.
\end{proof}

\begin{proof}[Proof of \cref{cor:alpha}]
Over $\R$ and $\C$ the commutative rank equals $\rk$ \cite[Section~3, Lemma~1]{FR04}. If $\dim V=s\le t$, then $\ncrk(V)/\rk(V)\le2s/(s+1)\le2t/(t+1)$ by \cref{thm:main}. For odd $t$, \cref{prop:exterior} with $s=t$ attains $2t/(t+1)=2-1/\lceil t/2\rceil$. For even $t$, \cref{prop:exterior} with $s=t-1$ gives $\alpha_\F(t)\ge2(t-1)/t=2-2/t$.
\end{proof}

\subsection{Fields of characteristic zero}\label{sec:char0}

For an infinite field $\mathbb K$ and a subspace $V\subseteq\mathbb K^{m\times n}$ put $\rk(V)=\max\{\rank X:\ X\in V\}$, which is the commutative rank \cite[Section~3, Lemma~1]{FR04}, and define $\ncrk(V)$ by \eqref{eq:ncrk}, with $W$ ranging over the $\mathbb K$-subspaces of $\mathbb K^n$. By \cref{thm:FR} this is the rank over the free skew field, and the proof of \cref{lem:basic} shows $\rk(V)\le\ncrk(V)\le\min(m,n)$. For a field $\mathbb L\supseteq\mathbb K$ let $V_{\mathbb L}\subseteq\mathbb L^{m\times n}$ be the $\mathbb L$-linear span of $V$. The next lemma generalizes \cref{lem:realcomplex}. For the noncommutative rank the invariance is also noted in \cite[proof of Corollary~3]{FR04}, with a reference to \cite{Coh95}. We give a direct proof from \eqref{eq:ncrk}.

\begin{lemma}\label{lem:extension}
Let $\mathbb K\subseteq\mathbb L$ be fields with $\mathbb K$ infinite, and let $V\subseteq\mathbb K^{m\times n}$ be a subspace. Then $\dim_{\mathbb L}V_{\mathbb L}=\dim_{\mathbb K}V$, $\rk(V_{\mathbb L})=\rk(V)$ and $\ncrk(V_{\mathbb L})=\ncrk(V)$.
\end{lemma}

\begin{proof}
We use repeatedly that the rank of a matrix with entries in a field $\mathbb E$ does not change when $\mathbb E$ is replaced by a larger field, since it is the largest size of a nonzero minor. Let $A_1,\dots,A_s$ be a basis of $V$.

\emph{Dimension.} The matrix whose columns are the entries of $A_1,\dots,A_s$ has rank $s$ over $\mathbb K$, hence over $\mathbb L$. So the $A_i$ are linearly independent over $\mathbb L$.

\emph{Rank.} Clearly $\rk(V)\le\rk(V_{\mathbb L})$. Let $\rho=\rk(V_{\mathbb L})$. Some $\rho\times\rho$ minor of $\sum_ix_iA_i$ is a polynomial $P\in\mathbb K[x_1,\dots,x_s]$ that does not vanish at some point of $\mathbb L^s$. So $P\ne0$, and since $\mathbb K$ is infinite, $P$ does not vanish at some point of $\mathbb K^s$. This gives an element of $V$ of rank at least $\rho$.

\emph{Noncommutative rank.} For a field $\mathbb E\supseteq\mathbb K$ and an $\mathbb E$-subspace $W\subseteq\mathbb E^n$ put $f_{\mathbb E}(W)=\dim_{\mathbb E}V_{\mathbb E}(W)-\dim_{\mathbb E}W$, so that $\ncrk(V_{\mathbb E})=n+\min f_{\mathbb E}$. If $W$ is spanned by vectors $w_1,\dots,w_b$, then $V_{\mathbb E}(W)$ is spanned by the vectors $A_iw_j$. Hence $f_{\mathbb E}(W)$ is the rank of the matrix with columns $A_iw_j$ minus the rank of the matrix with columns $w_j$.

If $U\subseteq\mathbb K^n$ is a subspace with basis $w_1,\dots,w_b$ and $W\subseteq\mathbb E^n$ is the $\mathbb E$-span of $U$, these two ranks are the same over $\mathbb K$ and over $\mathbb E$, so $f_{\mathbb E}(W)=f_{\mathbb K}(U)$. Hence $\min f_{\mathbb E}\le\min f_{\mathbb K}$, that is, $\ncrk(V_{\mathbb L})\le\ncrk(V)$. For the converse we show $\min f_{\mathbb K}\le\min f_{\mathbb L}$ in three steps.

(a) \emph{A finitely generated subfield.} Let $W\subseteq\mathbb L^n$ attain $\min f_{\mathbb L}$, with basis $w_1,\dots,w_b$, and let $\mathbb L'\subseteq\mathbb L$ be the field generated over $\mathbb K$ by the coordinates of the $w_j$. Let $W'\subseteq\mathbb L'^n$ be the $\mathbb L'$-span of the $w_j$. The two ranks that define $f$ are the same over $\mathbb L'$ and over $\mathbb L$, so $f_{\mathbb L'}(W')=f_{\mathbb L}(W)$ and $\min f_{\mathbb L'}\le\min f_{\mathbb L}$.

(b) \emph{Rational function fields.} Let $\mathbb K_1=\mathbb K(\tau_1,\dots,\tau_N)$ be a field of rational functions over $\mathbb K$ and let $W\subseteq\mathbb K_1^n$ be a subspace. Choose a basis $w_1,\dots,w_b$ of $W$ with entries in the polynomial ring $\mathbb K[\tau]$, by clearing denominators, and let $c=\dim V_{\mathbb K_1}(W)$. Some $b\times b$ minor $\delta(\tau)$ of the matrix $[w_1,\dots,w_b]$ is a nonzero polynomial, and every $(c+1)\times(c+1)$ minor of the matrix $M(\tau)$ with columns $A_iw_j(\tau)$ is the zero polynomial. Since $\mathbb K$ is infinite, there is $\tau^0\in\mathbb K^N$ with $\delta(\tau^0)\ne0$. The vectors $w_j(\tau^0)\in\mathbb K^n$ span a subspace $W_0$ of dimension $b$, and $V(W_0)$ is spanned by the columns of $M(\tau^0)$, which has rank at most $c$. So $f_{\mathbb K}(W_0)\le c-b=f_{\mathbb K_1}(W)$, and $\min f_{\mathbb K}\le\min f_{\mathbb K_1}$.

(c) \emph{Finite extensions.} Let $\mathbb E$ be a field containing $\mathbb K$, let $\mathbb E'\supseteq\mathbb E$ be a field with $[\mathbb E':\mathbb E]=e<\infty$, and put $V'=V_{\mathbb E}$. We show $\min f_{\mathbb E}\le\min f_{\mathbb E'}$; this step uses no further hypothesis on $\mathbb E$. Choose a basis $\lambda_1,\dots,\lambda_e$ of $\mathbb E'$ over $\mathbb E$ and identify $\mathbb E'^n$ with $\mathbb E^n\otimes\mathbb E^e$ by $\sum_lu_l\lambda_l\mapsto\sum_lu_l\otimes\varepsilon_l$, where $u_l\in\mathbb E^n$ and $\varepsilon_1,\dots,\varepsilon_e$ is the standard basis of $\mathbb E^e$; similarly for $\mathbb E'^m$. Then $A\in V'$ acts as $A\otimes I_e$. Let $\mathcal V=\{A\otimes I_e:\ A\in V'\}$, a space of $\mathbb E$-linear maps from $\mathbb E^n\otimes\mathbb E^e$ to $\mathbb E^m\otimes\mathbb E^e$, and for $\mathbb E$-subspaces $Y\subseteq\mathbb E^n\otimes\mathbb E^e$ put $g(Y)=\dim_{\mathbb E}\mathcal V(Y)-\dim_{\mathbb E}Y$.

Let $W\subseteq\mathbb E'^n$ be an $\mathbb E'$-subspace. Each $A\in V'$ commutes with multiplication by elements of $\mathbb E'$, so $AW$ is an $\mathbb E'$-subspace, and so is $\mathcal V(W)=\sum_iA_iW$. It contains all vectors $Aw$ with $A\in V'_{\mathbb E'}=V_{\mathbb E'}$ and $w\in W$, because $(\sum_i\mu_iA_i)w=\sum_iA_i(\mu_iw)$ for $\mu_i\in\mathbb E'$, and it is contained in $V_{\mathbb E'}(W)$. Hence $\mathcal V(W)=V_{\mathbb E'}(W)$. Dimensions over $\mathbb E$ are $e$ times dimensions over $\mathbb E'$, so $g(W)=e\,f_{\mathbb E'}(W)$.

Next, $\min g\ge e\min f_{\mathbb E}$. The function $g$ satisfies $g(Y_1+Y_2)+g(Y_1\cap Y_2)\le g(Y_1)+g(Y_2)$, as in the proof of \cref{lem:realcomplex}. So, as there, the minimizers of $g$ are closed under sums and intersections, and there is a minimizer $Y^*$ that contains every minimizer. For $h\in GL_e(\mathbb E)$ we have $(A\otimes I_e)(I_n\otimes h)=(I_m\otimes h)(A\otimes I_e)$, so $\mathcal V((I_n\otimes h)Y)=(I_m\otimes h)\mathcal V(Y)$ and $g((I_n\otimes h)Y)=g(Y)$. Hence $(I_n\otimes h)Y^*$ is a minimizer, and $(I_n\otimes h)Y^*\subseteq Y^*$. Let $E_{jl}$ be the elementary matrices of size $e\times e$. For $j\ne l$, taking $h=I_e+E_{jl}$ shows that $Y^*$ is invariant under $I_n\otimes E_{jl}$, and then also under $I_n\otimes E_{jl}E_{lj}=I_n\otimes E_{jj}$ (if $e=1$ there is nothing to show). Let $U=\{u\in\mathbb E^n:\ u\otimes\varepsilon_1\in Y^*\}$. If $\sum_lu_l\otimes\varepsilon_l\in Y^*$, then applying $I_n\otimes E_{1l}$ gives $u_l\otimes\varepsilon_1\in Y^*$, so $u_l\in U$. If $u\in U$, then $u\otimes\varepsilon_l=(I_n\otimes E_{l1})(u\otimes\varepsilon_1)\in Y^*$. Hence $Y^*=U\otimes\mathbb E^e$. Then $\mathcal V(Y^*)=V'(U)\otimes\mathbb E^e$ and $g(Y^*)=e\,f_{\mathbb E}(U)\ge e\min f_{\mathbb E}$.

Together, $e\,f_{\mathbb E'}(W)=g(W)\ge\min g\ge e\min f_{\mathbb E}$ for every $\mathbb E'$-subspace $W$.

\emph{Conclusion.} Let $\mathbb L'$ be as in (a). It is finitely generated over $\mathbb K$, so some of its generators form a transcendence basis $\tau_1,\dots,\tau_N$ over $\mathbb K$, and $\mathbb L'$ is finitely generated and algebraic, hence finite, over $\mathbb K_1=\mathbb K(\tau_1,\dots,\tau_N)$, which is a field of rational functions over $\mathbb K$. By (b), by (c) with $\mathbb E=\mathbb K_1$ and $\mathbb E'=\mathbb L'$, and by (a),
\[
 \min f_{\mathbb K}\le\min f_{\mathbb K_1}\le\min f_{\mathbb L'}\le\min f_{\mathbb L}.\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:char0}
Let $\F$ be a field of characteristic zero and let $V\subseteq\F^{m\times n}$ be a nonzero subspace of dimension $s$. Then $\ncrk(V)\le\frac{2s}{s+1}\rk(V)$, where $\rk(V)$ is the commutative rank. For odd $s$ the $\F$-span of the matrices $C_1,\dots,C_s$ of \cref{prop:exterior} has dimension $s$ and attains equality. The statements of \cref{cor:alpha} hold for $\alpha_\F$.
\end{corollary}

\begin{proof}
Let $A_1,\dots,A_s$ be a basis of $V$, let $\F_0\subseteq\F$ be the subfield generated by their entries, and let $V_0$ be the $\F_0$-span of the $A_i$, so that $V=(V_0)_\F$. The field $\F_0$ is finitely generated over $\mathbb Q$. It has a finite transcendence basis $\tau_1,\dots,\tau_N$ over $\mathbb Q$ and is a finite extension of $\mathbb Q(\tau_1,\dots,\tau_N)$. Since $\C$ has infinite transcendence degree over $\mathbb Q$, there are algebraically independent $z_1,\dots,z_N\in\C$, and $\tau_j\mapsto z_j$ defines an embedding of $\mathbb Q(\tau_1,\dots,\tau_N)$ into $\C$. It extends to an embedding $\iota:\F_0\to\C$ because $\F_0$ is algebraic over $\mathbb Q(\tau_1,\dots,\tau_N)$ and $\C$ is algebraically closed. Let $V_1\subseteq\iota(\F_0)^{m\times n}$ be the image of $V_0$ under $\iota$, applied entrywise. Since $\iota$ is an isomorphism onto the field $\iota(\F_0)$, the space $V_1$ has the same dimension and the same two ranks as $V_0$. All fields involved are infinite. By \cref{lem:extension}, applied to $\F_0\subseteq\F$ and to $\iota(\F_0)\subseteq\C$, the spaces $V$, $V_0$, $V_1$ and $(V_1)_\C$ have the same dimension $s$, the same rank and the same noncommutative rank. \Cref{thm:main} for $(V_1)_\C$ gives the inequality.

The matrices $C_i$ have entries in $\{0,1,-1\}$, and $\mathbb Q\subseteq\F$. By \cref{lem:extension}, applied to $\mathbb Q\subseteq\F$ and to $\mathbb Q\subseteq\C$, their $\F$-span has the same dimension and ranks as $V_s$, so equality holds by \cref{prop:exterior}. Since $\F$ is infinite, the commutative rank equals $\rk$, and the proof of \cref{cor:alpha} applies without change.
\end{proof}

\begin{remark}\label{rem:algorithm}
Let $A_1,\dots,A_s$ be integer $n\times n$ matrices spanning a space $V$ of dimension $s$. The algorithm of \cite[Theorem~1.18]{GGOW20} computes the rank of $\sum_ix_iA_i$ over the free skew field over $\mathbb Q$ in deterministic polynomial time; \cite{IQS18} gives such an algorithm over sufficiently large fields. This rank is at least the commutative rank, as noted before \cref{lem:extension}, and at most $\frac{2s}{s+1}$ times the commutative rank by \cref{cor:char0}. In terms of the approximation ratio this is weaker than the deterministic polynomial-time approximation scheme of Bl\"aser, Jindal and Pandey \cite{BJP18}, which, for every fixed $\epsilon>0$, finds an element of $V$ of rank at least $1-\epsilon$ times the commutative rank.
\end{remark}

\section{A single matrix in a balanced span}\label{sec:score}

For a nonzero subspace $V\subseteq\C^{d\times d}$ put
\[
 F(V)=\max_{0\ne X\in V}\frac{\nuc X^2}{d\,\fro X^2}\in(0,1].
\]
By \cref{lem:sv} and the equality case of the Cauchy--Schwarz inequality, $F(V)=1$ if and only if $V$ contains a nonzero multiple of a unitary matrix. Let $\Pi_V$ be the orthogonal projection onto $V$ in the Frobenius inner product. For a unit vector $X\in V$, $\max_U|\ip XU|=\nuc X$ over unitary $U$, and for a unitary $U$, $\max\{|\ip XU|:\ X\in V,\ \fro X=1\}=\fro{\Pi_VU}$. Exchanging the two maxima,
\begin{equation}\label{eq:overlap}
 F(V)=\max_{U\text{ unitary}}\frac{\fro{\Pi_VU}^2}{d}.
\end{equation}

\begin{proof}[Proof of \cref{thm:score}]
Let $g$ be a standard complex Gaussian vector in $\C^s$ and $X=\sum_ig_iA_i\in V$. By \cref{lem:moments,lem:vectors} with $L=R=I_d$ and $\tr K=\tr R=d$,
\[
 \E\fro X^4=d^2+\tr K^2,\qquad \E\tr(XX^*)^2=2d .
\]
For every $X\in V$, \cref{lem:sv} and the definition of $F(V)$ give
\[
 \fro X^6\le\nuc X^2\tr(XX^*)^2\le d\,F(V)\fro X^2\tr(XX^*)^2,
\]
hence $\fro X^4\le d\,F(V)\tr(XX^*)^2$; this also holds for $X=0$. Taking expectations, $d^2+\tr K^2\le2d^2F(V)$, that is
\[
 F(V)\ge\frac{1+\tr(K^2)/d^2}{2}.
\]
A maximizer in the definition of $F(V)$ gives the first inequality of the theorem. The second follows from $\tr K^2\ge(\tr K)^2/s=d^2/s$, since $K$ is a positive semidefinite $s\times s$ matrix.

For the equality statement let $s=2a+1$, $d=\binom sa$, $V=V_s$ and $A_i=C_i/\sqrt{a+1}$. By \cref{prop:exterior}(1), $\sum A_iA_i^*=\sum A_i^*A_i=I_d$ and $K=\frac{d}{s}I_s$, so $\tr K^2/d^2=1/s$ and both lower bounds equal $\frac{s+1}{2s}$. By \cref{prop:exterior}(2), $\nuc X^2=\frac{s+1}{2s}d\fro X^2$ for every $X\in V_s$.
\end{proof}

\begin{remark}[Relation to the noncommutative Grothendieck inequality]\label{rem:haagerup}
In the notation of \cref{sec:rounding}, let $\mathsf M(X,Y)=\ip{\Pi_VY}{\Pi_VX}$. By the Cauchy--Schwarz inequality and \eqref{eq:overlap}, $\mathrm{OPT}=\max_U\fro{\Pi_VU}^2=d\,F(V)$. The lists $A_1,\dots,A_s$ of \cref{thm:score} are feasible and give $\sum_i\mathsf M(A_i,A_i)=\sum_i\fro{A_i}^2=d$, so $\mathrm{SDP}\ge d$. Haagerup's inequality $\mathrm{SDP}\le2\,\mathrm{OPT}$ therefore gives $F(V)\ge\frac12$, the weaker form of \cref{thm:score}. In fact $\mathrm{SDP}=d$, by the Cauchy--Schwarz argument at the end of the proof of \cref{prop:rounding}. So the lists $A_i$ attain $\mathrm{SDP}$, and \cref{prop:rounding} with $\epsilon=0$ gives $F(V)\ge\frac{s+1}{2s}$, the second inequality of \cref{thm:score}. The first inequality and the equality cases do not follow in this way.
\end{remark}

\begin{remark}[Quantum reading]\label{rem:quantum}
Identify $X\in\C^{d\times d}$ with the vector $\sum_{j,l}X_{jl}\,e_j\otimes e_l\in\C^d\otimes\C^d$. Write $|A\rangle$ for the vector of $A$. Then $\rho=\frac1d\sum_i|A_i\rangle\langle A_i|$ is a state supported on $V$. Its partial traces are $\frac1d\sum_iA_iA_i^*$ and $\frac1d\sum_i(A_i^*A_i)^\top$, so the hypothesis of \cref{thm:score} says that $\rho$ has maximally mixed marginals, and $\tr\rho^2=\tr(K^2)/d^2$. Conversely, a state of rank $s$ with maximally mixed marginals supported on $V$ arises in this way from its spectral decomposition $\rho=\sum_ip_i|\psi_i\rangle\langle\psi_i|$, with $|A_i\rangle=\sqrt{dp_i}\,|\psi_i\rangle$. The maximally entangled unit vectors are the vectors $U/\sqrt d$ with $U$ unitary, so by \eqref{eq:overlap} $F(V)$ is the largest overlap $\langle\psi|\Pi_V|\psi\rangle$ of $V$ with a maximally entangled vector $\psi$. \Cref{thm:score} says $F(V)\ge\frac{1+\tr\rho^2}2\ge\frac{s+1}{2s}$.
\end{remark}

\begin{remark}[A finite search]\label{rem:finite}
The Gaussian vector in the proof of \cref{thm:score} can be replaced by the random vector $z$ of \cref{lem:vectors}(3). Both moments are then multiplied by $\frac s{s+1}$, so $\E[\fro X^4-\theta_0d\tr(XX^*)^2]=0$ for $\theta_0=\frac{1+\tr(K^2)/d^2}2$. Atoms with $X=0$ contribute nothing, and $\E\fro X^4>0$. Hence one of the at most $3^s+s$ atoms gives $X\ne0$ with $\fro X^4\ge\theta_0d\tr(XX^*)^2$, and then $\nuc X^2\ge\fro X^6/\tr(XX^*)^2\ge\theta_0d\fro X^2$ by \cref{lem:sv}.
\end{remark}

The bound of \cref{thm:score} cannot be replaced by the existence of an invertible matrix. For $d=3$ the family in the next proposition consists of the Kraus operators of the channel $\rho\mapsto\frac12(\tr(\rho)I_3-\rho^\top)$ of Werner and Holevo \cite[(6) and (7)]{WH02}. Up to a unitary change of basis, this channel is the spin-$1$ example of Landau and Streater \cite{LS93} of a unital channel that is not a convex combination of unitary conjugations. Gurvits \cite[Example~2.6]{Gur02} uses the same example and remarks that it lifts to all dimensions $N\ge3$.

\begin{proposition}\label{prop:skew}
For $d\ge3$ let
\[
 V=\spn\Bigl\{\tfrac1{\sqrt2}(E_{jl}-E_{lj}),\ 1\le j<l\le3;\ \ E_{tt},\ 4\le t\le d\Bigr\}\subseteq\C^{d\times d}.
\]
The listed matrices $A_1,\dots,A_{d}$ satisfy $\sum A_iA_i^*=\sum A_i^*A_i=I_d$, but every element of $V$ is singular.
\end{proposition}

\begin{proof}
For $A=\frac1{\sqrt2}(E_{jl}-E_{lj})$ we have $AA^*=A^*A=\frac12(E_{jj}+E_{ll})$. Each index in $\{1,2,3\}$ occurs in two of the three pairs, so these terms sum to the identity on the first three coordinates. The matrices $E_{tt}$ give the rest. Every $X\in V$ is block diagonal with a $3\times3$ block $S$ satisfying $S^\top=-S$. Then $\det S=\det S^\top=-\det S$, so $\det S=0$ and $\det X=0$.
\end{proof}

Skalski, Todorov and Turowska \cite{STT25} define the coupling capacity $\alpha(E)$ of a projection $E$ on $\C^d\otimes\C^d$ with respect to two normalized traces. For the projection $E$ onto a subspace $V$ one has $\alpha(E)=1$ exactly when some state with maximally mixed marginals is supported on $V$. They prove that for $d=2$ this happens if and only if $V$ contains a maximally entangled vector \cite[Proposition~3.10(i)]{STT25}, and they ask whether their Proposition~3.10 remains valid in higher dimensions \cite[end of Section~3]{STT25}. The classical example above answers this for part~(i) in the negative. Indeed, by \cref{prop:skew} and \cref{rem:quantum}, the analogue of part~(i) fails for every $d\ge3$: the space $V$ supports a state with maximally mixed marginals, and it contains no multiple of a unitary matrix. \Cref{thm:score} gives the quantitative substitute $F(V)\ge\frac{s+1}{2s}$, where $s$ is the rank of the state. In the example of \cref{prop:skew} with $d=3$, $V$ is the exterior space $V_3$ after a signed permutation of the rows, so $F(V)=F(V_3)=\frac23$ by \cref{prop:exterior}(2).

\begin{remark}[Projective capacity]\label{rem:gamma}
Skalski, Todorov and Turowska also define the projective coupling capacity $\gamma(E)$ \cite[Definition~2.3]{STT25}. It is the infimum of $(\rank\Pi_1+\rank\Pi_2)/d$ over all projections $\Pi_1,\Pi_2$ on $\C^d$ with
\[
 E\le(\Pi_1\otimes I)\vee(I\otimes\Pi_2).
\]
The orthogonal complement of the range of $(\Pi_1\otimes I)\vee(I\otimes\Pi_2)$ is $\operatorname{range}(I-\Pi_1)\otimes\operatorname{range}(I-\Pi_2)$. So the condition says $(I-\Pi_1)X(I-\Pi_2)^\top=0$ for all $X\in V$, that is, $V$ maps $W=\operatorname{range}(I-\Pi_2^\top)$, a subspace of dimension $d-\rank\Pi_2$, into $\operatorname{range}\Pi_1$. Then $d-\dim W+\dim V(W)\le\rank\Pi_1+\rank\Pi_2$. Conversely, for any subspace $W$ the projections $\Pi_1$ onto $V(W)$ and $\Pi_2=I-\Pi_W^\top$, where $\Pi_W$ is the projection onto $W$, satisfy the condition with $\rank\Pi_1+\rank\Pi_2=d-\dim W+\dim V(W)$. By \eqref{eq:ncrk}, $d\,\gamma(E)=\ncrk(V)$. \Cref{thm:main} therefore reads $d\,\gamma(E)\le\frac{2s}{s+1}\rk(V)$ for $s=\dim V$.

Let $\dim V=1$, so that $E=E_\xi$ is the projection onto the span of a unit vector $\xi$, and let $X\ne0$ be the matrix of $\xi$. Then $\ncrk(V)=\rank X$: \cref{lem:basic} gives $\ncrk(V)\ge\rank X$, and $W=\ker X$ gives the value $d-\dim\ker X=\rank X$ in \eqref{eq:ncrk}. The rank of $X$ is the Schmidt rank $\operatorname{SR}(\xi)$ of $\xi$, so
\[
 \gamma(E_\xi)=\frac{\operatorname{SR}(\xi)}d .
\]
For $d=2$ this is \cite[Proposition~3.10(ii)]{STT25}: $\gamma(E_\xi)=1$ if $\xi$ is entangled and $\gamma(E_\xi)=\frac12$ if $\xi$ is separable. For $d\ge3$ the value of $\gamma(E_\xi)$ is $\frac jd$ for a vector of Schmidt rank $j$, and every $j\in\{1,\dots,d\}$ occurs. So part~(ii) of \cite[Proposition~3.10]{STT25} does not hold as stated in higher dimensions; an entangled vector $\xi$ has $\gamma(E_\xi)=1$ only if its Schmidt rank is $d$.
\end{remark}

\section{A rounding bound}\label{sec:rounding}

Let $\mathsf M:\C^{d\times d}\times\C^{d\times d}\to\C$ be linear in the first argument and conjugate linear in the second. Put
\[
 \mathrm{OPT}=\max_{U,W\text{ unitary}}|\mathsf M(U,W)|,
\]
and let $\mathrm{SDP}$ be the supremum of $|\sum_{i=1}^N\mathsf M(X_i,Y_i)|$ over all $N\ge1$ and all lists $X_1,\dots,X_N$ and $Y_1,\dots,Y_N$ in $\C^{d\times d}$ with
\[
 \sum_iX_iX_i^*=\sum_iX_i^*X_i=\sum_iY_iY_i^*=\sum_iY_i^*Y_i=I_d .
\]
In the notation of \cite{NRV14}, with $\mathsf M(A,B)=\sum M_{ijkl}A_{ij}\overline{B_{kl}}$, these are $\mathrm{Opt}_\C(M)$ and $\mathrm{SDP}_\C(M)$; a list of length $N$ is a vector-valued matrix with entries in $\C^N$. Haagerup's noncommutative Grothendieck inequality gives $\mathrm{SDP}\le2\,\mathrm{OPT}$ \cite{Haa85}, \cite[(1.16)]{NRV14}, and the constant $2$ is sharp \cite{HI95}. Naor, Regev and Vidick turned Haagerup's argument into an efficient rounding procedure \cite[Theorem~1.4]{NRV14}. Replacing their random phases by the random vector of \cref{lem:vectors}(2) gives the following.

\begin{proposition}\label{prop:rounding}
Let $0\le\epsilon\le1$. If lists $X_1,\dots,X_s$ and $Y_1,\dots,Y_s$ as above satisfy $|\sum_{i=1}^s\mathsf M(X_i,Y_i)|\ge(1-\epsilon)\,\mathrm{SDP}$, then
\[
 \mathrm{OPT}\ \ge\ \frac{s+1}{2s}\,(1-\epsilon)^2\,\mathrm{SDP}.
\]
For $\epsilon=0$ and every odd $s$ there are $d$ and $\mathsf M$ with equality.
\end{proposition}

We use the following fact from \cite[(1.19) and (1.20)]{NRV14}: the function $\phi(t)=(2\cosh(\pi t/2))^{-1}$ is a probability density on $\R$, and for a random $t$ with this density
\begin{equation}\label{eq:sech}
 \E\,\lambda^{it}=\frac{2\lambda}{1+\lambda^2}\qquad(\lambda>0),\qquad\text{hence}\qquad \E\,\lambda^{it}=2\lambda-\E\,\lambda^{2+it}.
\end{equation}
We also use that every contraction $Z\in\C^{d\times d}$ is the average of two unitaries: if $Z=U_1\operatorname{diag}(\cos\vartheta_j)U_2^*$ is a singular value decomposition, then $Z=\frac12(U_1\operatorname{diag}(e^{i\vartheta_j})U_2^*+U_1\operatorname{diag}(e^{-i\vartheta_j})U_2^*)$. By sesquilinearity, $|\mathsf M(Z_1,Z_2)|\le\mathrm{OPT}$ for all contractions $Z_1,Z_2$.

\begin{proof}[Proof of \cref{prop:rounding}]
If $\mathrm{SDP}=0$ or $\epsilon=1$ there is nothing to prove, since $\mathrm{OPT}\ge0$. So let $\mathrm{SDP}>0$ and $\epsilon<1$. Multiplying $\mathsf M$ by a complex number of modulus one changes neither $\mathrm{OPT}$ nor $\mathrm{SDP}$, so we may assume that $\sum_i\mathsf M(X_i,Y_i)$ is real and at least $(1-\epsilon)\mathrm{SDP}$. Let $z$ be the random vector of \cref{lem:vectors}(2), let $c>0$, and put
\[
 A=c\sum_iz_iX_i,\qquad B=c\sum_iz_iY_i,
\]
with polar decompositions $A=U|A|$ and $B=W|B|$, $U,W$ unitary. Write $|A|=\sum_j\sigma_jP_j$ and $|B|=\sum_l\tau_lQ_l$ with rank-one spectral projections, and define complex powers by $|A|^{\zeta}=\sum_j\sigma_j^{\zeta}P_j$ with the convention $0^{\zeta}=0$; similarly for $|B|$. Then
\[
 \mathsf M\bigl(U|A|^{it},W|B|^{-it}\bigr)=\sum_{j,l}(\sigma_j\tau_l)^{it}\,\mathsf M(UP_j,WQ_l),
\]
and the same expansion holds with the exponents $1$ and $2\pm it$ in place of $\pm it$. Apply \eqref{eq:sech} to each $\lambda=\sigma_j\tau_l>0$; for $\lambda=0$ both sides of the second identity in \eqref{eq:sech} are $0$. This gives
\begin{equation}\label{eq:nrv}
 \E_t\,\mathsf M\bigl(U|A|^{it},W|B|^{-it}\bigr)=2\,\mathsf M(A,B)-\E_t\,\mathsf M\bigl(U|A|^{2+it},W|B|^{2-it}\bigr).
\end{equation}
On the left both arguments are contractions, so after averaging over $z$ the left side has modulus at most $\mathrm{OPT}$.

On the right, $\E_z\mathsf M(A,B)=c^2\sum_{i,k}\E[z_i\overline{z_k}]\,\mathsf M(X_i,Y_k)=c^2\sum_i\mathsf M(X_i,Y_i)$, which is real and at least $c^2(1-\epsilon)\mathrm{SDP}$. For the last term fix $t$. List the atoms $z$ of the law of $z$ with their probabilities $\pi_z$, and put $X'_z=\sqrt{\pi_z}\,U_z|A_z|^{2+it}$ and $Y'_z=\sqrt{\pi_z}\,W_z|B_z|^{2-it}$. Then $\sum_z\mathsf M(X'_z,Y'_z)=\E_z\mathsf M(U|A|^{2+it},W|B|^{2-it})$ and, since $U$ is unitary,
\[
 \sum_zX'_zX'^*_z=\E_z\,U|A|^4U^*=\E\,(AA^*)^2,\qquad \sum_zX'^*_zX'_z=\E\,|A|^4=\E\,(A^*A)^2 .
\]
By \eqref{eq:m2} with $\theta=\frac s{s+1}$ and $\sum X_iX_i^*=\sum X_i^*X_i=I_d$, both sums equal $\frac{2c^4s}{s+1}I_d$. The same holds for the $Y'_z$. Dividing both lists by $\sqrt\beta$, $\beta=\frac{2c^4s}{s+1}$, gives a feasible pair of lists, so $|\sum_z\mathsf M(X'_z,Y'_z)|\le\beta\,\mathrm{SDP}$. Taking real parts in \eqref{eq:nrv} and averaging over $z$ and $t$,
\[
 \mathrm{OPT}\ \ge\ 2c^2(1-\epsilon)\,\mathrm{SDP}-\frac{2c^4s}{s+1}\,\mathrm{SDP}.
\]
The choice $c^2=(1-\epsilon)\frac{s+1}{2s}$ gives the claim.

For the equality case let $s=2a+1$, $d=\binom sa$, $V=V_s$ as in \cref{prop:exterior}, and $\mathsf M(X,Y)=\ip{\Pi_VY}{\Pi_VX}=\tr((\Pi_VY)^*\Pi_VX)$. By the Cauchy--Schwarz inequality and \eqref{eq:overlap}, $\mathrm{OPT}=\max_U\fro{\Pi_VU}^2=d\,F(V)=\frac{s+1}{2s}d$. For feasible lists, $|\sum\mathsf M(X_i,Y_i)|\le\sum\fro{X_i}\fro{Y_i}\le(\sum\fro{X_i}^2)^{1/2}(\sum\fro{Y_i}^2)^{1/2}=d$, and the lists $X_i=Y_i=C_i/\sqrt{a+1}$, $i\le s$, reach $d$. So $\mathrm{SDP}=d$ is attained by lists of length $s$, and $\mathrm{OPT}=\frac{s+1}{2s}\mathrm{SDP}$.
\end{proof}

\begin{remark}\label{rem:rounding}
In \cref{prop:rounding} the error $\epsilon$ is measured against the unrestricted relaxation $\mathrm{SDP}$. The proposition is therefore not a bound on a Grothendieck-type constant for lists of length $s$: if the best value $v$ of lists of length $s$ is far below $\mathrm{SDP}$, it only gives $\mathrm{OPT}\ge\frac{s+1}{2s}v^2/\mathrm{SDP}$. The argument is about expectations; it does not address the discretization of $t$ or numerical precision, which \cite{NRV14} treat for their algorithm.
\end{remark}

\section{Real spans with scalar marginals}\label{sec:real}

In this section $p\ge q\ge2$ and $V\subseteq\R^{p\times q}$ is a subspace of codimension $h=pq-\dim V$, with the inner product $\ip XY=\tr(X^\top Y)$. For $X\in V$ let $X\otimes X$ be the operator $H\mapsto\ip XHX$ on $V$, and let $\Sym(V)$ be the space of symmetric operators on $V$. Let
\[
 \Phi:\Sym(V)\to\Sym_p\times\Sym_q,\qquad \Phi(X\otimes X)=(XX^\top,X^\top X),
\]
be the linear map determined by these values. It exists: in an orthonormal basis $F_1,\dots,F_N$ of $V$, $\Phi(G)=(\sum_{a,b}G_{ab}F_aF_b^\top,\sum_{a,b}G_{ab}F_a^\top F_b)$ with $G_{ab}=\ip{F_a}{GF_b}$. It is unique because the operators $X\otimes X$ span $\Sym(V)$. Both components of $\Phi(G)$ have trace $\tr G$.

A family $X_1,\dots,X_N$ in $V$ has frame operator $G=\sum_iX_i\otimes X_i\succeq0$, and $G\succ0$ exactly when the $X_i$ span $V$. Every $G\succ0$ arises in this way, for instance with $N=\dim V$. The \emph{marginals} of the family are $\Phi(G)=(\sum X_iX_i^\top,\sum X_i^\top X_i)$. We say that $G$ has \emph{scalar marginals} if $\Phi(G)=\lambda(I_p/p,\,I_q/q)$ for some $\lambda\in\R$. If $\mathcal A:V\to\R^N$, $H\mapsto(\ip{X_i}H)_i$, is the corresponding measurement map, then $\mathcal A^*\mathcal A=G$, so the condition number of $\mathcal A$ is the square root of the ratio of the extreme eigenvalues of $G$. If two families are related by an invertible linear recombination, $X'_i=\sum_jT_{ij}X_j$, they span the same $V$; operator scaling $X\mapsto PXQ$, as in \cite{Gur04,Fra18}, replaces $V$ by another space and is not allowed here.

For symmetric $A\in\Sym_p$ and $B\in\Sym_q$ put
\[
 \mathsf q_{A,B}(X)=\tr(AXX^\top)+\tr(BX^\top X).
\]
For $G=\sum X_i\otimes X_i$ one has $\tr(A\Phi_1(G))+\tr(B\Phi_2(G))=\sum_i\mathsf q_{A,B}(X_i)=\tr(Q_{A,B}G)$, where $Q_{A,B}\in\Sym(V)$ is the operator of the restriction of $\mathsf q_{A,B}$ to $V$. By linearity this pairing identity holds for all $G\in\Sym(V)$.

\begin{definition}\label{def:stable}
$V$ is \emph{stable} if some positive definite $G\in\Sym(V)$ has scalar marginals and $\Phi$ maps $\Sym(V)$ onto $\mathcal E=\{(A,B)\in\Sym_p\times\Sym_q:\ \tr A=\tr B\}$.
\end{definition}

Zhou, Ying, Yu and Ying give a dual criterion for the existence of a coupling of two given states that is supported in a given subspace \cite[Theorem~2 of arXiv:1803.10393v1]{ZYYY18}. The next lemma is a sign criterion of the same kind for full-rank frames with scalar marginals.

\begin{lemma}\label{lem:criterion}
$V$ is stable if and only if, for every pair $(A,B)\ne(0,0)$ of symmetric matrices with $\tr A=\tr B=0$, the form $\mathsf q_{A,B}$ takes a positive and a negative value on $V$. Consequently every subspace containing a stable subspace is stable, and the set of stable subspaces of a given dimension is open.
\end{lemma}

\begin{proof}
Let $\mathcal Z$ be the space of pairs $(A,B)$ of trace-zero symmetric matrices and $\Psi(G)\in\mathcal Z$ the pair of trace-free parts of $\Phi(G)$, so that $\Phi(G)=\Psi(G)+(\tr G)(I_p/p,I_q/q)$. For $(A,B)\in\mathcal Z$ the pairing of $(A,B)$ with $\Psi(G)$ equals its pairing with $\Phi(G)$.

Suppose the sign condition holds. The set $\mathcal C=\{\Psi(G):\ G\succeq0,\ \tr G=1\}$ is the convex hull of the points $\Psi(X\otimes X)$ with $X\in V$, $\fro X=1$, and it is compact and convex. If $0$ were not an interior point of $\mathcal C$ relative to $\mathcal Z$, a supporting or separating hyperplane would give $(A,B)\in\mathcal Z\setminus\{0\}$ with $\mathsf q_{A,B}(X)\ge0$ for all $X\in V$, contrary to the sign condition. So $\mathcal C$ contains a ball in $\mathcal Z$ around $0$, and $\Psi$ maps $\Sym(V)$ onto $\mathcal Z$. Since $0\in\mathcal C$, there is $G_0\succeq0$ with $\tr G_0=1$ and $\Psi(G_0)=0$, so $\Phi(G_0)=(I_p/p,I_q/q)$. For $Y\in\mathcal Z$ choose $G$ with $\Psi(G)=Y$; then $\Phi(G-(\tr G)G_0)=Y$. Hence $\Phi$ is onto $\mathcal E=\mathcal Z\oplus\R(I_p/p,I_q/q)$. Let $G_1=I_V/\dim V$. For small $\epsilon>0$ the point $-\epsilon\Psi(G_1)/(1-\epsilon)$ lies in the ball, so it equals $\Psi(G_2)$ with $G_2\succeq0$, $\tr G_2=1$. Then $G=\epsilon G_1+(1-\epsilon)G_2\succ0$ has $\Psi(G)=0$, that is, scalar marginals.

Conversely, let $V$ be stable, let $G=\sum_iX_i\otimes X_i\succ0$ have $\Phi(G)=\lambda(I_p/p,I_q/q)$, and let $(A,B)\in\mathcal Z$ with $\mathsf q_{A,B}\ge0$ on $V$. Then $\sum_i\mathsf q_{A,B}(X_i)=\lambda(\tr A/p+\tr B/q)=0$, so $\mathsf q_{A,B}(X_i)=0$ for all $i$. A positive semidefinite form that vanishes at the vectors $X_i$ vanishes on their span, which is $V$. So $Q_{A,B}=0$, and $(A,B)$ is orthogonal to the range of $\Phi$, which contains $\mathcal Z$. Hence $(A,B)=0$. Applying this to $(-A,-B)$ as well gives the sign condition.

The sign condition passes to larger subspaces. For openness, the function $(A,B,V)\mapsto\max\{\mathsf q_{A,B}(X):\ X\in V,\ \fro X=1\}$ is continuous on the product of the unit sphere of $\mathcal Z$ and the Grassmannian. If $V$ is stable it is positive on the compact set $\{V\}\times$ sphere, hence on a neighbourhood of it; the same holds for $(-A,-B)$.
\end{proof}

We use Gale's feasibility theorem \cite{Gal57} in the following bipartite form.

\begin{lemma}\label{lem:gale}
Let $a\in\R_{\ge0}^p$ and $b\in\R_{\ge0}^q$ with $\sum_ia_i=\sum_jb_j$, and let $c_{ij}\ge0$. There is $f\in\R^{p\times q}$ with $0\le f_{ij}\le c_{ij}$, row sums $a$ and column sums $b$ if and only if, for all sets $R$ of rows and $C$ of columns,
\[
 \sum_{i\in R}a_i-\sum_{j\in C}b_j\ \le\ \sum_{i\in R,\ j\notin C}c_{ij}.
\]
\end{lemma}

\begin{proof}
Necessity is clear: the flow from $R$ is $\sum_Ra_i$, at most $\sum_Cb_j$ of it can end in $C$, and the rest uses cells from $R$ to the complement of $C$. For sufficiency, consider the network whose nodes are the rows and the columns, with capacity $c_{ij}$ from row $i$ to column $j$ and capacity $0$ on all other ordered pairs, and with demand $-a_i$ at row $i$ and $b_j$ at column $j$. Gale's feasibility theorem \cite[Section~2]{Gal57} says that the demand is feasible if and only if $d(S')\le c(S,S')$ for every set $S$ of nodes, where $S'$ is the complement of $S$, $d(S')$ is the total demand of $S'$ and $c(S,S')$ the total capacity from $S$ to $S'$. If $S'$ consists of the rows $R'$ and the columns $C'$, this reads $\sum_{C'}b_j-\sum_{R'}a_i\le\sum_{i\notin R',\,j\in C'}c_{ij}$; with $R$ the complement of $R'$, $C$ the complement of $C'$ and $\sum a=\sum b$ it is the displayed condition. A feasible flow $f$ has $0\le f_{ij}\le c_{ij}$, sends at most $a_i$ out of row $i$ and at least $b_j$ into column $j$; since $\sum a=\sum b$, all these inequalities are equalities.
\end{proof}

\begin{theorem}[Threshold]\label{thm:threshold}
Let $p\ge q\ge2$. If $h<q(1-1/p)$, every subspace $V\subseteq\R^{p\times q}$ of codimension $h$ is stable. For every integer $h$ with $q(1-1/p)\le h<pq$ there is a subspace $V$ of codimension $h$ such that no positive definite $G\in\Sym(V)$ has scalar marginals.
\end{theorem}

\begin{proof}
Let $(A,B)\ne(0,0)$ be trace-free, with spectral decompositions $A=\sum_i\alpha_iu_iu_i^\top$ and $B=\sum_j\beta_jv_jv_j^\top$. In the orthonormal basis $u_iv_j^\top$ of $\R^{p\times q}$, $\mathsf q_{A,B}(\sum x_{ij}u_iv_j^\top)=\sum_{i,j}(\alpha_i+\beta_j)x_{ij}^2$. Call a cell $(i,j)$ positive if $\alpha_i+\beta_j>0$. We show that there are at least $q(1-1/p)$ positive cells. The same argument for $(-A,-B)$ gives at least $q(1-1/p)$ cells with $\alpha_i+\beta_j<0$. Then the positive and the negative eigenspaces of $\mathsf q_{A,B}$ have dimension larger than $h$, so both meet $V$ nontrivially, and \cref{lem:criterion} applies.

Suppose there are fewer than $q(1-1/p)$ positive cells, and let $\mathcal S$ be the set of the other cells. For a set $R$ of $k$ rows let $N(R)$ be the set of columns $j$ with $(i,j)\in\mathcal S$ for some $i\in R$. If $1\le k\le p-1$ and $|N(R)|\le kq/p$, then the cells $(i,j)$ with $i\in R$, $j\notin N(R)$ are positive, and there are at least $k(q-kq/p)=\frac qp\,k(p-k)\ge q(1-1/p)$ of them, a contradiction. So $|N(R)|>kq/p$ for $1\le k\le p-1$. Every column meets $\mathcal S$, because a column of positive cells would give $p>q(1-1/p)$ positive cells.

We claim that there is $w\in\R^{p\times q}$ with row sums $1/p$, column sums $1/q$, $w_{ij}>0$ on $\mathcal S$ and $w_{ij}=0$ off $\mathcal S$. Fix $\epsilon>0$ and look for $w=\epsilon\mathbf 1_{\mathcal S}+f$ with $f\ge0$ supported on $\mathcal S$. Then $f$ must have row sums $a_i=1/p-\epsilon\deg_{\mathcal S}(i)$ and column sums $b_j=1/q-\epsilon\deg_{\mathcal S}(j)$, which are nonnegative for small $\epsilon$ and have equal totals. Use \cref{lem:gale} with $c_{ij}=1$ on $\mathcal S$ and $c_{ij}=0$ elsewhere. If some cell of $\mathcal S$ in the rows $R$ lies outside $C$, the right side of the condition is at least $1\ge\sum_ia_i$, and the condition holds. Otherwise $N(R)\subseteq C$, and since $b\ge0$ it suffices that $\sum_Ra_i\le\sum_{N(R)}b_j$. Since every cell of $\mathcal S$ in the rows $R$ lies in the columns $N(R)$,
\[
 \sum_{j\in N(R)}b_j-\sum_{i\in R}a_i\ \ge\ \frac{|N(R)|}q-\frac{|R|}p-\epsilon pq .
\]
For $1\le|R|\le p-1$ this is positive for small $\epsilon$ by the strict inequalities above. For $R$ the set of all rows, $N(R)$ is the set of all columns and both totals agree. This proves the claim.

Now
\[
 \sum_{(i,j)\in\mathcal S}w_{ij}(\alpha_i+\beta_j)=\sum_i\frac{\alpha_i}p+\sum_j\frac{\beta_j}q=\frac{\tr A}p+\frac{\tr B}q=0,
\]
and every term is at most $0$. Since $w>0$ on $\mathcal S$, $\alpha_i+\beta_j=0$ on $\mathcal S$. The sum over all cells is $q\tr A+p\tr B=0$, so the sum over the positive cells is $0$ and there are none. Hence $\alpha_i+\beta_j=0$ for all $i,j$, so all $\alpha_i$ are equal, all $\beta_j$ are equal, and $\tr A=\tr B=0$ forces $A=B=0$. This contradiction proves the first part.

For the second part let first $h\ge q$. Take any nonzero subspace $V$ of codimension $h$ of the space of matrices whose first row is zero. For every family in $V$ the entry $(1,1)$ of $\sum X_iX_i^\top$ is zero, while scalar marginals of a positive definite $G$ require $\sum X_iX_i^\top=(\tr G/p)I_p\ne0$. If $p>q$, then $q(1-1/p)>q-1$, so every integer $h\ge q(1-1/p)$ satisfies $h\ge q$. If $p=q$, it remains to treat $h=q-1$. Let $V$ consist of the matrices whose first row vanishes outside the entry $(1,1)$; it has codimension $q-1$. Suppose $G=\sum X_i\otimes X_i\succ0$ has scalar marginals; as $p=q$ both marginals equal $\mu I_q$ with $\mu>0$. The energy of row $1$ is $\sum_i(X_i)_{11}^2=\mu$, and the energy of column $1$ is $\sum_i(X_i)_{11}^2+\sum_i\sum_{t\ge2}(X_i)_{t1}^2=\mu$. So $(X_i)_{t1}=0$ for all $i$ and $t\ge2$. The $X_i$ span $V$, which contains $E_{21}$, a contradiction.
\end{proof}

\begin{theorem}[Sharp condition number]\label{thm:interval}
Let $p\ge q\ge2$ and $0\le h<q(1-1/p)$. Put
\[
 T=(p-1)q-ph>0,\qquad \delta=1+\frac hT,\qquad \kappa=1+\frac{ph}T=\frac{(p-1)q}T .
\]
Every subspace $V\subseteq\R^{p\times q}$ of codimension $h$ carries $G\in\Sym(V)$ with
\begin{equation}\label{eq:interval}
 I_V\preceq G\preceq\kappa I_V,\qquad \Phi(G)=(\delta q\,I_p,\ \delta p\,I_q).
\end{equation}
Conversely, let $V$ be spanned by the elementary matrices $E_{ij}$ of all cells except $h$ cells of the first row. If $G\succ0$ on $V$ has scalar marginals, then $\lambda_{\max}(G)\ge\kappa\,\lambda_{\min}(G)$.
\end{theorem}

\begin{proof}
\emph{Coordinate spaces.} Let $V$ be spanned by $E_{ij}$, $(i,j)\in\mathcal S$, with $|\mathcal S|=pq-h$. We look for $G=\sum_{\mathcal S}w_{ij}E_{ij}\otimes E_{ij}$ with $w_{ij}\in[1,\kappa]$, row sums $\delta q$ and column sums $\delta p$; then $G$ is diagonal in the orthonormal basis $(E_{ij})$ of $V$ and $\Phi(G)=(\sum w_{ij}E_{ii},\sum w_{ij}E_{jj})=(\delta qI_p,\delta pI_q)$. Write $w=1+f$ on $\mathcal S$. Then $f$ needs capacity $\kappa-1$ on each cell of $\mathcal S$ and $0$ elsewhere, row sums $a_i=\delta q-\deg(i)\ge0$ and column sums $b_j=\delta p-\deg(j)\ge0$, where $\deg$ counts cells of $\mathcal S$; both totals equal $\delta pq-|\mathcal S|$. Let $R$ be a set of $i$ rows and $C$ a set of $j$ columns, and let $e(\cdot,\cdot)$ count cells of $\mathcal S$. Since $\sum_Ra=\delta iq-e(R,C)-e(R,C^c)$ and $\sum_Cb=\delta jp-e(R,C)-e(R^c,C)$, the condition of \cref{lem:gale} becomes
\begin{equation}\label{eq:cut}
 \delta(iq-jp)\ \le\ \kappa\,e(R,C^c)-e(R^c,C).
\end{equation}
Put $u=i(q-j)$ and $v=(p-i)j$, so $iq-jp=u-v$. If $u=0$, the left side is $-\delta v\le-v\le-e(R^c,C)$, which is at most the right side. If $u>0$, then $i\ge1$ and $j\le q-1$. At most $h$ cells are missing, so $e(R,C^c)\ge u-h$, and $e(R^c,C)\le v$. It therefore suffices that $\kappa(u-h)-v-\delta(u-v)\ge0$. Using $\kappa-\delta=(p-1)h/T$, $\delta-1=h/T$ and $\kappa h=(p-1)qh/T$ one finds the identity
\begin{equation}\label{eq:slack}
 \kappa(u-h)-v-\delta(u-v)=\frac hT\,(i-1)\bigl((p-1)q-pj\bigr),
\end{equation}
and $(p-1)q-pj\ge(p-1)q-p(q-1)=p-q\ge0$. So \eqref{eq:cut} holds, and \cref{lem:gale} gives $f$.

\emph{Every space.} The set $\Omega=\{\Phi(G):\ I_V\preceq G\preceq\kappa I_V\}$ is compact and convex. By the separation theorem it contains $\tau=(\delta qI_p,\delta pI_q)$ if, for every $(A,B)\in\Sym_p\times\Sym_q$,
\[
 \max_{I_V\preceq G\preceq\kappa I_V}\tr(Q_{A,B}G)\ \ge\ \tr(A\,\delta qI_p)+\tr(B\,\delta pI_q)=\delta(q\tr A+p\tr B).
\]
Let $\nu_1\le\dots\le\nu_{pq-h}$ be the eigenvalues of $Q_{A,B}$. Writing $G=I_V+H$ with $0\preceq H\preceq(\kappa-1)I_V$, the maximum equals $\Sigma(\nu)=\sum_l[\nu_l+(\kappa-1)\max(\nu_l,0)]$. Let $y_1\le\dots\le y_{pq}$ be the eigenvalues of $\mathsf q_{A,B}$ on $\R^{p\times q}$, which are the numbers $\alpha_i+\beta_j$ in the notation of the proof of \cref{thm:threshold}. By the Courant--Fischer min-max principle, $\nu_l\ge y_l$ for $l\le pq-h$. As $\Sigma$ is increasing in each argument, $\Sigma(\nu)\ge\sum_{l\le pq-h}[y_l+(\kappa-1)\max(y_l,0)]$. The values $y_1,\dots,y_{pq-h}$ are the numbers $\alpha_i+\beta_j$ for the cells $(i,j)$ of a set $\mathcal S'$ of $pq-h$ cells. The coordinate case, which is a statement about weights on a set of cells, gives weights $w_{ij}\in[1,\kappa]$ on $\mathcal S'$ with row sums $\delta q$ and column sums $\delta p$. Since $wy\le y+(\kappa-1)\max(y,0)$ for $w\in[1,\kappa]$,
\begin{align*}
 \sum_{l\le pq-h}\bigl[y_l+(\kappa-1)\max(y_l,0)\bigr]\ &\ge\ \sum_{(i,j)\in\mathcal S'}w_{ij}(\alpha_i+\beta_j)\\
 &=\delta q\sum_i\alpha_i+\delta p\sum_j\beta_j=\delta(q\tr A+p\tr B).
\end{align*}

\emph{Sharpness.} Let $V$ be as in the statement, let $G\succ0$ on $V$ have scalar marginals, and scale $G$ so that $\lambda_{\min}(G)=1$. Let $\kappa'=\lambda_{\max}(G)$ and $\Phi(G)=(\delta'qI_p,\delta'pI_q)$. For a remaining cell $(i,j)$ put $g_{ij}=\ip{E_{ij}}{GE_{ij}}\in[1,\kappa']$. If $G=\sum_kX_k\otimes X_k$, then $g_{ij}=\sum_k(X_k)_{ij}^2$, so row $i$ of the weights $g$ sums to the $i$-th diagonal entry of $\sum_kX_kX_k^\top$, namely $\delta'q$, and column $j$ sums to $\delta'p$. Consider one of the $q-h$ columns $j$ that still meet row $1$. Its other $p-1$ cells carry weight at least $p-1$, so $g_{1j}\le\delta'p-(p-1)$. Summing over these columns, $\delta'q\le(q-h)(\delta'p-(p-1))$, that is, $\delta'T\ge(p-1)(q-h)$. The largest weight in row $1$ is at least the average, so
\[
 \kappa'\ \ge\ \frac{\delta'q}{q-h}\ \ge\ \frac{(p-1)q}T=\kappa.\qedhere
\]
\end{proof}

Thus every $V$ of codimension $h<q(1-1/p)$ is spanned by a family with scalar marginals whose measurement map has condition number at most $\sqrt\kappa$, and for some $V$ of each such codimension no family with scalar marginals does better.

\begin{example}\label{ex:numbers}
For $4\times4$ matrices the threshold is $h<3$. One missing direction costs at most $\kappa=\frac{12}8=\frac32$, two cost at most $\kappa=\frac{12}4=3$, and three can make scalar marginals impossible. For $p=q=100$ and $h=50$, $\kappa=\frac{9900}{4900}\approx2.02$.
\end{example}

\section{Computations}\label{sec:computations}

No proof in this paper depends on a computation. We checked the finite identities and the examples by computer, in open software (Python~3 with the standard library, NumPy, SciPy and SymPy). The arithmetic is exact except where floating point is stated. The scripts are in the supplement, with a README that lists each script, how to run it and its expected output. All scripts finish in under a minute on a laptop.
\begin{enumerate}
\item \texttt{exterior\_check.py} (exact integer and rational arithmetic). For $s=3,5,7$ it builds the matrices $C_i$ of \cref{prop:exterior} and checks part~(1), the identity $X_zX_z^*X_z=\|z\|^2X_z$ and $\rank X_z=\binom{s-1}a$ for random Gaussian-integer vectors $z$, and the values $\rk(V_s)=2,6,20$, $d=3,10,35$, $F(V_s)=\frac23,\frac35,\frac47$. It also certifies $\ncrk(V_s)=d$ independently of the proof: for random integer $k\times k$ matrices $T_i$ the matrix $\sum_iC_i\otimes T_i$ has rank $dk$ modulo the prime $2^{61}-1$, for $k=2,3,4$ respectively. The rank over $\mathbb Q$ is at least the rank modulo a prime, and if $W$ attains the minimum in \eqref{eq:ncrk}, then $\sum_iC_i\otimes T_i$ maps $W\otimes\C^k$ into $V(W)\otimes\C^k$, so its rank is at most $k\,\ncrk(V)$.
\item \texttt{moments\_check.py} (exact arithmetic in $\mathbb Q(i)$ and in $\mathbb Q(e^{2\pi i/3})$). For $s\le5$ it checks the second and fourth moments of the laws in \cref{lem:vectors}(2) and~(3) over all $4^s+s$, respectively $3^s+s$, atoms, and the identities \eqref{eq:m1}--\eqref{eq:m3} with $\theta=\frac s{s+1}$ for random $2\times3$ matrices with entries in $\mathbb Z[i]$, respectively $\mathbb Z[e^{2\pi i/3}]$.
\item \texttt{cuts\_check.py}. It verifies the identity \eqref{eq:slack} symbolically, and the sufficient inequality behind \eqref{eq:cut} in exact rational arithmetic for all $2\le q\le p\le20$, all admissible $h$ and all $0\le i\le p$, $0\le j\le q$ ($300{,}846$ cases). It checks the condition of \cref{lem:gale} exactly, for all row and column sets, on all $420$ coordinate patterns with $pq\le16$ and $h<q(1-1/p)$. A floating-point linear program confirms that on these patterns diagonal frames with scalar marginals reach the eigenvalue ratio $\kappa$, and not less when the missing cells lie in one row. A randomized search with integer data confirms the counting step in the proof of \cref{thm:threshold}.
\item \texttt{extension\_check.py} (exact arithmetic in finite fields). Step~(c) of the proof of \cref{lem:extension} uses no hypothesis on the field. For $300$ random and structured spaces of $3\times3$ and $4\times4$ matrices with entries in $\mathbb F_2$ or $\mathbb F_3$ it computes the minimum in \eqref{eq:ncrk} by listing all subspaces, over the prime field and over one of $\mathbb F_4$, $\mathbb F_8$, $\mathbb F_9$, $\mathbb F_{27}$, and confirms that the two values agree. The structured spaces include spaces with a common block of zeros after changes of bases, so that $\ncrk(V)<n$.
\item \texttt{skew\_sech\_check.py}. It checks \cref{prop:skew} for $d=3,\dots,8$ symbolically, the characteristic function \eqref{eq:sech} by numerical quadrature, and the optimal choice of $c$ in the proof of \cref{prop:rounding} symbolically.
\item \texttt{scaling\_illustration.py} (floating point, illustration only). It scrambles the exterior spaces by random invertible matrices on both sides, runs the update of \cref{lem:balance}, and confirms that $\varphi$ decreases, that $\sum B_i^*B_i\to I$, and that for the balanced tuple the chain of inequalities in the proof of \cref{thm:main} holds with equality.
\end{enumerate}

\section{Scope, limitations and open problems}\label{sec:open}

\emph{Fields.} \Cref{thm:main} is proved over $\C$ and transferred to every field of characteristic zero in \cref{cor:char0}. The proof uses positivity (operator scaling and Gaussian moments) and does not apply to fields of positive characteristic. Over every field the noncommutative rank is at most twice the commutative rank \cite[Section~1.1]{MZ26}. We do not know whether \cref{thm:main} holds, with the commutative rank in place of $\rk$, over fields of positive characteristic.

\emph{Even dimension.} We do not know whether the bound $\frac{2s}{s+1}$ is sharp for even $s\ge4$. Over a field $\F$ of characteristic zero, $\alpha_\F(s)$ lies in $[2-\frac2s,\,2-\frac2{s+1}]$. For $s=4$ this is $[\frac32,\frac85]$. For $s=2$ the bound $\frac43$ is not attained, since $\alpha_\F(2)=1$ \cite[Theorem~1.4]{Tom26}. If equality holds in \cref{thm:main}, then for the balanced tuples of \cref{lem:balance} with $\eta\to0$ the Gram matrices $K$ approach $\frac ksI_s$, and $\E[\,r\tr(XX^*)^2-\|X\|_F^4\,]\to0$. A description of the extremal spaces would be of interest.

\emph{Balanced spans.} \Cref{thm:score} bounds the nuclear norm of one element of a balanced span. It gives no lower bound on its smallest singular value, and \cref{prop:skew} shows that none is possible in general. For a real span $V$ the theorem, applied to $V_\C$, gives an element of $V_\C$. We do not know whether a real element with the same bound always exists.

\emph{Rounding.} \Cref{prop:rounding} measures the error against the unrestricted relaxation. We do not know whether there is a Grothendieck-type constant of order $\frac{2s}{s+1}$ for relaxations restricted to lists of length $s$.

\emph{Real spans.} \Cref{thm:threshold,thm:interval} concern real spans and real symmetric marginals. Their complex Hermitian analogues are not treated here.

\bibliographystyle{alpha}
\bibliography{noncommutative-rank-bound}

\end{document}